\documentclass[11pt,reqno]{amsart}
\newcommand*{\AuthorName}{Saijun Wang}
\newcommand*{\AuthorAddress}{}
\newcommand*{\AuthorEmail}{}

\usepackage[letterpaper,textwidth=155mm,textheight=224mm,centering,headsep=7mm]{geometry}
\usepackage{amssymb,mathtools,booktabs,tikz}
\usepackage{microtype}
\definecolor{linkink}{RGB}{25,65,100}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=linkink]{hyperref}
\hypersetup{pdftitle={The least volume of a hyperbolic link orbifold},
  pdfauthor={\AuthorName}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\FinalDepth}{13}
\newcommand{\NodeTotal}{588\,849\,025}
\theoremstyle{remark}

\newcommand{\OO}{\mathcal O}
\newcommand{\HH}{\mathbb H^3}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F_2}
\newcommand{\GL}{\mathrm{PSL}_2(\CC)}
\newcommand{\vw}{V_{\mathrm W}}
\newcommand{\vs}{V_*}
\newcommand{\vt}{v_3}
\newcommand{\vo}{v_8}
\newcommand{\vv}{0.1572}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ol}{\overline}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Ax}{\operatorname{Ax}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\ang}[1]{\langle #1\rangle}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}

\newcommand{\pkg}[1]{\texttt{\detokenize{#1}}}
\title[The least volume of a hyperbolic link orbifold]{The least volume of a hyperbolic link orbifold}
\ifx\AuthorName\empty\else
  \author{\AuthorName}
  \ifx\AuthorAddress\empty\else\address{\AuthorAddress}\fi
  \ifx\AuthorEmail\empty\else\email{\AuthorEmail}\fi
\fi
\date{}
\begin{document}
\begin{abstract}
We present a proposed computer-assisted proof of the Atkinson--Futer
conjecture on the least volume of an orientable hyperbolic link orbifold.
The conjectured minimum is one sixth of the volume of the Weeks manifold
and is attained uniquely by the orbifold with underlying space $S^3$
and singular link $7^2_1$ with labels two and three.
We impose no restriction on the underlying manifold.
For orbifolds containing a singular component of order three, we use
geometric constraints on distances between elliptic axes and arithmeticity
criteria. When all singular components have order two, a branched
covering argument reduces the small-volume case to a single singular
knot. An involution then produces a trivalent singular graph, whose
geometric configuration is excluded using trace inequalities and
interval arithmetic.
\end{abstract}

\maketitle

\section{Introduction}\label{intro}

Among orientable hyperbolic $3$-orbifolds whose singular set is a
link, which has least volume? We give an argument that the quotient of the
Weeks manifold proposed by Atkinson and Futer \cite{AF} is the
unique minimizer. Its underlying space is the $3$-sphere. A competing
orbifold may have a different underlying manifold and any number
of singular components.

\subsection*{The singular set and its labels}
We write $\OO=\HH/\Gamma$ for a connected, orientable, complete
hyperbolic $3$-orbifold of finite volume $V=\vol(\OO)$ and curvature $-1$.
Write $M=|\OO|$ for the underlying topological space, obtained by
forgetting the local group data. It is an orientable $3$-manifold.
The lattice $\Gamma<\GL$ is the orbifold fundamental group, whereas
$\pi_1 M$ denotes the ordinary fundamental group of $M$.

Let $p\colon\HH\to M$ be the quotient map. For $x\in M$ choose a
lift $\widetilde x$ and let $\Gamma_{\widetilde x}$ be its stabilizer
in $\Gamma$. The \emph{singular set} of $\OO$ is
\[
 \Sigma=\Sigma(\OO):=
 \{x\in M:\Gamma_{\widetilde x}\ne\{1\}\}
 =p\left(\bigcup_{1\ne g\in\Gamma}\operatorname{Fix}_{\HH}(g)\right).
\]
The stabilizers of different lifts of $x$ are conjugate, so the definition
is independent of the lift. A point outside $\Sigma$ is \emph{regular}.

We call $\OO$ a \emph{link orbifold} if $\Sigma$ is a finite disjoint
union of embedded circles, possibly empty. Thus $\Sigma$ has no vertices
and all cusp cross sections are tori. Along a component $J$ of $\Sigma$
the local group is cyclic of constant order $n_J\ge2$. A neighborhood
of a point of $J$ is modelled on a ball modulo rotation through
$2\pi/n_J$ about a diameter. The integer $n_J$ is the \emph{label}
of $J$, and $2\pi/n_J$ is its cone angle. We call a link orbifold
\emph{reduced} if every label belongs to $\{2,3\}$
\cite[Definition~2.4]{AF}. We allow isometries of either orientation.

\subsection*{The candidate of Atkinson and Futer}
Let $L=L_2\cup L_3\subset S^3$ be the link in Figure~\ref{fig:OL}.
In Rolfsen's notation it is $7^2_1$ \cite{Rol}, also tabulated as
$L7a6$ \cite{KA}. The subscript on $L_j$ specifies the label of that
component. Set
\[
 \OO_L=(S^3,L_2(2)\cup L_3(3)).
\]
Thus $|\OO_L|=S^3$ and $\Sigma(\OO_L)=L_2\cup L_3$. The cone angles
are $\pi$ on $L_2$ and $2\pi/3$ on $L_3$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=stealth,font=\small,
    strand/.style={line width=1.48pt},
    high/.style={preaction={draw=white,line width=5.8pt}}]
 \definecolor{thirdstrand}{RGB}{0,90,153}
 \begin{scope}[scale=.97]
   \coordinate (a) at (-1.175,1.177795);
   \coordinate (b) at ( 1.175,1.177795);
   \coordinate (c) at ( 2.35,0);
   \coordinate (d) at ( 1.175,-1.177795);
   \coordinate (e) at (-1.175,-1.177795);
   \coordinate (f) at (-2.35,0);
   \coordinate (Q) at (0,.33);
   \def\oval{(0,0) ellipse [x radius=2.35,y radius=1.36]}
   \draw[strand] \oval;
   \draw[strand,thirdstrand,high]
     (c) .. controls (3.94,0) and (1.86,-3.22) .. (d)
         .. controls (.90,-.36) and (-.90,-.36) .. (e)
         .. controls (-1.86,-3.22) and (-3.94,0) .. (f)
         .. controls (-1.46,0) and (-.88,-.12) .. (Q)
         .. controls (.44,.555) and (1.02,.71) .. (b)
         .. controls (1.64,2.58) and (-1.64,2.58) .. (a)
         .. controls (-1.02,.71) and (-.44,.555) .. (Q)
         .. controls (.88,-.12) and (1.46,0) .. (c);
   \begin{scope}
     \clip (Q) circle (.46);
     \draw[strand,thirdstrand,high]
       (a) .. controls (-1.02,.71) and (-.44,.555) .. (Q)
           .. controls (.88,-.12) and (1.46,0) .. (c);
   \end{scope}
   \foreach \pt in {a,c,e}{
     \begin{scope}
       \clip (\pt) circle (.33);
       \draw[strand,high] \oval;
     \end{scope}
   }
   \node[thirdstrand,right] at (1.53,1.97) {$L_3$};
   \draw[thirdstrand,thin] (1.50,1.97)--(.97,1.97);
   \node[below,inner sep=2pt] at (0,-1.36) {$L_2$};
 \end{scope}
 \begin{scope}[xshift=6.55cm,yshift=.21cm]
   \node (W) at (0,1.67) {$W$};
   \node (K) at (-1.86,0) {$5_2(3)$};
   \node (J) at (1.86,0) {$9_{49}(2)$};
   \node (O) at (0,-1.67) {$\mathcal O_L$};
   \draw[->,semithick] (W) -- node[above left] {$3$} (K);
   \draw[->,semithick] (W) -- node[above right] {$2$} (J);
   \draw[->,semithick] (K) -- node[below left] {$2$} (O);
   \draw[->,semithick] (J) -- node[below right] {$3$} (O);
 \end{scope}
\end{tikzpicture}
\caption{The singular link of $\OO_L$ (left), drawn from the crossing
data in \cite{KA}. The oval $L_2$ has order two and $L_3$ has order
three. A gap marks the lower strand. The arrows on the right give
the degrees of the orbifold covers from the Weeks manifold $W$ to
$\OO_L$ through two knot orbifolds \cite[Section~4.4]{MV}.}
\label{fig:OL}
\end{figure}

The crossings in Figure~\ref{fig:OL} are crossings of a projection.
The two circles are disjoint in $S^3$. Erasing $L_3$ leaves an oval,
and erasing $L_2$ leaves a diagram with a single crossing, removable
by a Reidemeister move. Thus both components are unknotted. Orient
them arbitrarily. Of the six mixed crossings, two have one sign and
four the opposite sign, so $|\operatorname{lk}(L_2,L_3)|=1$.
An orientation-preserving diffeomorphism of $S^3$ interchanges the
components of the unlabelled link \cite[pp.~302--303]{RZ}. Hence
interchanging the two labels gives an equivalent labelled pair.

For a knot $J\subset S^3$, write $J(n)$ for the orbifold with underlying
space $S^3$ and singular knot $J$ of order $n$. Mednykh and Vesnin
\cite[Section~4.4]{MV} identified the labelled link above as a quotient
of the Weeks manifold $W$. In their description the double cover of
$S^3$ branched along $L_2$ is $S^3$, and $L_3$ lifts to the knot $5_2$.
The branching removes the order-two isotropy, while the lifted knot
retains order three. This gives the orbifold cover
$\OO_K=5_2(3)\to\OO_L$ used by Atkinson and Futer \cite[Figure~1]{AF}.
Equivalently, $L_2$ is the image of the fixed circle of the covering
involution and $L_3$ is the image of the singular knot. Similarly, in the three-fold cyclic cover of
$S^3$ branched along $L_3$, the lift of $L_2$ is $9_{49}$ with
order two \cite{MV,RZ}.

The cyclic three-fold cover of $\OO_K$ is $W$. Since volume multiplies
by the degree of an orbifold cover, writing $\vw=\vol(W)$ gives
\[
 \vs:=\vol(\OO_L)=\frac{\vol(\OO_K)}{2}
     =\frac{\vw}{6}=0.15711\ldots .
\]

\noindent\textbf{Conjecture} (Atkinson--Futer \cite[Conjecture~1.4]{AF}).
\emph{For every orientable hyperbolic link orbifold $\OO$ of finite
volume, $\vol(\OO)\ge\vw/6$. Equality holds if and only if $\OO$ is
isometric to the labelled orbifold $\OO_L$ of Figure~\ref{fig:OL}.}

Atkinson and Futer proved the conjecture under the hypothesis
$H_1(M;\ZZ/6)=0$ \cite[Theorem~1.5]{AF}. They also showed that a
minimizer is closed and reduced and must have a component of order two
\cite[Theorems~1.6 and~2.1]{AF}. More recently, Futer and Shalen
\cite[Theorem~1.3]{FS} restricted the topology of $M$ when $V\le\vs$.
Their list includes small Seifert fibered spaces, certain connected sums,
and manifolds that split along an essential torus.

\subsection*{Main results}
Suppose first that $\Sigma$ is nonempty and all labels are two. A double cover of $M$
branched over all of $\Sigma$ would resolve every singularity and
give a manifold of volume $2V$. When $M$ is closed, such a cover
exists precisely when the full link represents zero in
$H_1(M;\ZZ/2\ZZ)$ \cite[Lemma~3.1]{AF}. Our first theorem gives
a volume bound even when this homology class is nonzero.

Write $C_n=\ZZ/n\ZZ$ and $\FF=\ZZ/2\ZZ$. For a link $J\subset M$,
$[J]\in H_1(M;\FF)$ denotes the sum of the classes of its components.
A group is \emph{virtually cyclic} if it contains a cyclic subgroup of
finite index. This includes finite groups. Set
\[
 b=\pi\left(\frac23-\frac{\log 3}{2}\right)=0.36869\ldots .
\]

\begin{thm}[Links with all labels two]\label{top}
Let $\OO$ be a closed link orbifold. Suppose $\Sigma\ne\varnothing$
and every component of $\Sigma$ has order two.
\begin{enumerate}
\item If $\pi_1 M$ is not virtually cyclic, then $V>0.29$.
If, in addition, $\Sigma$ is a knot, then $V\ge b$.
\item If $\Sigma$ has at least two components, then $V\ge b/2=0.18434\ldots$.
\item If $V<b/2$, then $\Sigma$ is a knot and $\pi_1 M$ is virtually cyclic.
There is a surjection $\psi:\pi_1 M\to C_4$ whose reduction modulo two
takes $[\Sigma]$ to $1$.
\end{enumerate}
\end{thm}

The constant $b$ is half the volume of a ball of radius $(\log 3)/2$
in $\HH$. We find a center on a singular geodesic where the ball embeds
up to the stabilizer of the axis. A short translation along that axis
may identify points of the ball. In this case the volume of a central
slice still gives a useful estimate. We then pass to a double cover
branched over all but one component. The factor of two in part~(2)
comes from this cover. The proof in Sections~\ref{small} and~\ref{covers}
uses neither of the parameter searches below. It does use the
minimum-volume theorem for closed orientable hyperbolic manifolds
\cite{GMM,Milley}.

Our main result is the following. Its proof uses two computer-assisted
lemmas. Lemma~\ref{a3} concerns distances between axes of order three.
Lemma~\ref{a2} concerns short words in half-turns.

\begin{thm}[Atkinson--Futer conjecture]\label{main}
Let $\OO$ be a connected,
orientable, complete hyperbolic $3$-orbifold of finite volume whose
singular set is a link. The underlying manifold is arbitrary, and
$\OO$ may be closed or cusped.
\begin{enumerate}
\item If every singular component has order two or three and
$\vol(\OO)\le\vv$, then $\OO$ is isometric to $\OO_L$.
\item For arbitrary labels,
\[
              \vol(\OO)\ \ge\ \frac{\vol(W)}{6}=0.15711\ldots .
\]
Equality holds if and only if $\OO$ is isometric to $\OO_L$.
In particular, the unique minimizer has underlying space $S^3$ and
singular link $7^2_1$ with the labels shown in Figure~\ref{fig:OL}.
\end{enumerate}
\end{thm}

Part~(2) is the Atkinson--Futer conjecture. Part~(1) uses a slightly
larger cutoff for reduced orbifolds. To prove (2), suppose $V\le\vs$ and
replace every label greater than three by three. The resulting
orbifold is hyperbolic, and its volume decreases strictly if any
label changes \cite[Proposition~2.5]{AF}. This argument gives
no gap above $\vs$ for arbitrary labels.

\subsection*{Outline of the reduction}
The arithmetic case can be settled by considering the action of finite
subgroups on cosets (Section~\ref{arith}). For a component of order
three, the distance between two nearest lifts and the complex length
of a longitudinal isometry give two complex parameters.
In Section~\ref{three} we use these parameters to force one of
three polynomial equations. One gives forbidden torsion, and the
other two give arithmeticity.

The remaining case is a single knot of order two. In Section~\ref{short}
we find a half-turn and a loxodromic element that generate a subgroup of
finite index. A symmetry of their axes descends to an involution of
$\OO$. Its quotient has two singular vertices joined by an edge, with
a loop at each vertex (Section~\ref{graph}). The nearest translate of
a vertex off the line containing the joining edge gives another
half-turn. We bound its distance from the vertex in Section~\ref{vertex}.
Short words in this half-turn and the vertex stabilizer give
incompatible trace and displacement inequalities
(Sections~\ref{quat}--\ref{conclusion}).

Section~\ref{guts} is independent of the classification. It records
how the orders on singular arcs enter the volume inequality of Futer
and Shalen. Appendices~\ref{app3} and~\ref{app2} give the interval proofs of
Lemmas~\ref{a3} and~\ref{a2}. The accompanying source files and
run records are in \pkg{anc/}. Throughout, finite decimals in inequalities are exact rationals.

\subsection*{Geometric conventions}
A half-turn is rotation through $\pi$ about a geodesic. For an elliptic
or loxodromic element $g$, we denote its axis by $\Ax(g)$.
A discrete subgroup is \emph{elementary} if it has a finite orbit in
$\HH\cup\partial_\infty\HH$. A lattice is a discrete group of finite
covolume. We use the standard language of Kleinian groups as in
\cite{MR}. We write $\vt$ and $\vo$ for the volumes of a regular
ideal tetrahedron and a regular ideal octahedron, respectively.

\section{Arithmetic lattices}\label{arith}
For a lattice $\Delta$ put $v(\Delta)=\vol(\HH/\Delta)$ and
\[
 e(\Delta)=\lcm\{\,|P|:P\le\Delta,\ |P|<\infty\,\}.
\]
Here $\lcm$ denotes the least common multiple. For instance, a reduced
link orbifold with both labels has $e(\Gamma)=6$, although $\Gamma$ has
no element of order six. The orders in the definition are bounded by the orders of
the local groups in the finite-volume quotient. A finite subgroup fixes a point of
$\HH$. In a link orbifold it is therefore cyclic.

Chinburg, Friedman, Jones and Reid use the divisibility of the degree of
a manifold cover by every local group order \cite[Lemma~2.2.2]{CFJR}.
For a cover that still has singularities we use the following variant.

\begin{lem}\label{div}
If $\Gamma\le\Lambda$ has index $n$, then $e(\Lambda)\mid n e(\Gamma)$ and
$e(\Lambda)v(\Lambda)\le e(\Gamma)v(\Gamma)$.
\end{lem}
\begin{proof}
A finite $P\le\Lambda$ acts on the left cosets of $\Gamma$. Each stabilizer $P\cap
g\Gamma g^{-1}$ has order dividing $e(\Gamma)$. The size of every orbit multiplied
by $e(\Gamma)$ is thus divisible by $|P|$. Sum over orbits and take the least common
multiple over $P$. The volume identity $nv(\Lambda)=v(\Gamma)$ gives the inequality.
\end{proof}

\begin{prop}\label{arprop}
For a closed arithmetic link orbifold with nonempty singular set and all labels two,
$V>0.2356$. For a closed reduced arithmetic link orbifold with at
least one component of order three, $V\le\vv$ implies $\OO\cong\OO_L$.
\end{prop}
\begin{proof}
By the description of maximal arithmetic Kleinian groups
\cite{Borel,MR}, we may choose a maximal arithmetic lattice $\Lambda$
containing $\Gamma$. Write $n=[\Lambda:\Gamma]$. If $e(\Lambda)v(\Lambda)\ge1$, the result follows
at once from Lemma~\ref{div}. Suppose then that this product is less than
one.

We use the enumeration in \cite[Section~2, especially (2.2) and
Table~1]{CFJR}. It is important here to distinguish the enumeration
from the statement of \cite[Theorem~2.0.1]{CFJR}, which assumes a
manifold cover of small volume. After (2.2) the enumeration uses the
bound on the product of the covolume and the least common multiple
of finite subgroup orders. It therefore applies to $\Lambda$. We
keep $G_9$ even though it is subsequently ruled out in \cite{CFJR}.
The following weaker lower bounds, rounded down from the data in
\cite[Table~1 and Section~3.3]{CFJR}, suffice. Here $d_i$ is a divisor
of $e(G_i)$.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$i$ &1&2&3&4&5&6&7&8&9\\
\midrule
$v(G_i)>$ & .0408 &.0526&.0659&.0785&.11781&.1579&.2280&.2453&.2783\\
$d_i$ &12&12&12&12&4&4&4&4&2\\
\bottomrule
\end{tabular}
\end{center}
In particular $e(\Lambda)v(\Lambda)>0.4712$. If all labels are two,
then $e(\Gamma)=2$, so $V>0.2356$.

If every label is three and $V\le\vv$, then
$e(\Lambda)v(\Lambda)\le3\vv$. Since $3\mid e(\Lambda)$ and
$4\mid e(G_i)$ for $i\le8$, each of the first eight entries would
give $e(\Lambda)v(\Lambda)>12(0.0408)>3\vv$. The ninth has
covolume greater than $\vv$. This also excludes this case without
the stronger estimate of \cite[Theorem~4.1]{AF}.

In the mixed case $e(\Gamma)=6$ and $e(\Lambda)v(\Lambda)\le 6\cdot\vv<1$. Since
$3\mid e(\Lambda)$, each of $G_5,\ldots,G_8$ would have $12\mid e(\Lambda)$,
contrary to the volume bound. The covolume alone excludes $G_9$. For
$G_1,\ldots,G_4$ the divisibility $12\mid6n$ makes $n$ even. Since $4v(G_1)>\vv$ and
$G_1$ has least covolume on the list, $n=2$.

Write $\Gamma=\ker(\eps:\Lambda\to C_2)$, using additive notation for $C_2$. Let $N$
be the subgroup generated by the torsion elements of $\Gamma$. It is characteristic
in $\Gamma$ and hence normal in $\Lambda$.
By Armstrong's theorem \cite{Arm}, $\pi_1 M\cong\Gamma/N$, since the
elements fixing points in $\HH$ are precisely the torsion elements.
We show $\Lambda/N\cong C_2$ using the generators $a,b,c$ of \cite[Proposition~3.1]{CFJR}.

For $G_1$ the relations $a^3=b^2=c^2=(acbc)^3=1$ imply $\eps(a)=\eps(b)=0$. For
$G_2$ this follows from $a^3=b^3=c^2=1$. Thus $a,b\in N$ and the quotient is
generated by the image of $c$. For $G_4$, the relations $a^2=b^2=c^2=(abc)^3=1$
imply that exactly two generators have image $1$. The third generator and $abc$ lie
in $N$, so the remaining two involutions have the same image in $\Lambda/N$.

For $G_3$ we use
\[
 a^2=b^2=c^2=(ca)^2=(abacab)^3=((ba)^3cbac)^2=1.
\]
The odd power implies $\eps(a)=\eps(c)$. If both are zero, $a,c\in N$. If both are
one and $\eps(b)=0$, then $b,ac\in N$. Each case gives the desired cyclic quotient.
Suppose all three images equal one. Set
\[
 p=ab,\qquad q=ac,\qquad w=pqp,\qquad t=p^{-3}qpq .
\]
Using $ac=ca$ gives $w=abacab$ and $t=(ba)^3cbac$. Thus $q,t\in\Gamma$,
$q^2=t^2=w^3=1$. Cyclic permutation and $q^2=1$ show
\[
 qt=q p^{-3}q p q\ \sim\ p^{-3}qp\ \sim\ p^{-2}q\ \sim\ w^{-1},
\]
where $\sim$ denotes conjugacy. If $w=1$, then $q=p^{-2}$ and $p^4=1$. Since $b=ap$,
$c=aq$ and $apa=p^{-1}$, the entire lattice would have order at most eight. Hence
$qt$ has order three and $q,t$ generate a dihedral group of order six inside
$\Gamma$, impossible. In every viable case $\Lambda/N$ is generated by an involution
and maps onto $C_2$. This proves $\pi_1 M=1$.

By \cite[Theorem~1.5]{AF}, $V\ge\vs$. Since $v(G_i)<0.066$ for $i=1,2,3$ by
\cite[Table~1]{CFJR}, we have $2v(G_i)<\vs$. Hence $\Lambda=G_4$ up to conjugacy and
$V=2v(G_4)$. To identify this volume exactly, apply the same argument to $\OO_L$,
which is arithmetic because the Weeks manifold is arithmetic \cite{CFJR}. It too
must have volume $2v(G_4)$. Equality in \cite[Theorem~1.5]{AF} now gives the claimed
isometry.
\end{proof}

\section{Axes of order three}\label{three}
We first record the estimate used whenever we drill a link. If a geodesic
link in a hyperbolic orbifold has disjoint embedded open tubes of radius
$r$, the volume after drilling is at most the original volume times
\[
 f(2r),\qquad f(u)=\coth^3 u\left(1+\frac{0.91}{\cosh u}\right).
\]
This is Atkinson and Futer's orbifold drilling estimate
\cite[Proposition~4.3]{AF}. It combines the manifold estimate of
Agol and Dunfield \cite[Theorem~10.1]{AST}, in the form used in
\cite[Lemma~3.1]{ACS}, with the tube density estimate of Przeworski
\cite[Theorem~4.3 and Corollary~4.4]{P}. We will also need the estimate
before the density bound is substituted (Lemma~\ref{bridge}).

\subsection{A nearest pair of axes}
Assume $\OO$ is closed, reduced, $V\le\vv$ and there is a component of order three.
Let $\mathcal A$ be the set of all lifts of all such components. There is a nearest
pair of distinct lines $A,B\in\mathcal A$. Indeed the embedded singular circles
admit disjoint tubes of some positive radius, and the lifts are locally finite.
Moving a sequence of common perpendiculars of bounded length into a fixed compact
fundamental set leaves finitely many pairs to consider. Put
\[
 d=d(A,B),\qquad h=\cosh d,\qquad r=d/2.
\]
All open $r$-tubes about lines of $\mathcal A$ are disjoint. No order-two axis
enters one of these tubes. Otherwise its half-turn would take the tube to an
intersecting translate. A half-turn preserving the core would have to fix it
pointwise or reverse it, both impossible by the local groups. In particular these
tubes give genuine collars for drilling.

\begin{lem}\label{bounds3}
We have $h<1.62$. The subgroup of translations induced on $A$ by
its setwise stabilizer has positive generator of length
\[
 0<\ell\le \frac{6\cdot0.91\cdot\vv}{\pi(h-1)}
 <\frac{0.274}{h-1}.
\]
\end{lem}
\begin{proof}
Drill the order-three components. The result $Q$ has torus cusps and any remaining
singular components are closed. By \cite[Lemma~2.2 and Proposition~4.3]{AF},
$\vt/2\le\vol Q\le V f(d)$. Both factors in $f$ decrease for $d>0$. At $\cosh d=1.62$ the upper bound with $V=\vv$ is below $0.505$, whereas $\vt/2>0.5074$.

The stabilizer acts by translations on $A$, since a direction reversal has a fixed
point there with noncyclic local group. The kernel has order three. Compactness of
the projected circle gives a least positive translation length $\ell$. The tube
about that circle has volume $\pi\ell\sinh^2r/3$. In a finite manifold cover, which
exists by Selberg's lemma
\cite{Sel,Alp}, its preimage is a packing of congruent tubes obtained from one orbit in $\HH$. The volume fraction is unchanged under the cover. The Dirichlet regions of this packing are periodic along their axes.
Thus the truncated ratios in \cite[Definition~1.1]{P} tend to the ratios
for one period. Summing over the components in the cover and using
\cite[Corollary~4.4]{P} bounds the volume fraction by $0.91$.
One may first take radii less than $r$ and then pass to the limit. Now $\sinh^2
r=(h-1)/2$ gives the assertion.
\end{proof}

\subsection{Line coordinates}
Identify $\mathfrak{sl}_2(\CC)$ with $\CC^3$ using the quaternion basis
$e_1,e_2,e_3$ displayed at the start of
Section~\ref{quat}. The bilinear product is $X\cdot Y=-\tr(XY)/2$ and $X\times
Y=[X,Y]/2$ for the matrix Lie bracket. Thus $XY=-(X\cdot Y)I+X\times Y$. We use the
same letter for an oriented line and the unit vector representing a lift of its
half-turn. Indeed $X\cdot X=1$ gives $X^2=-I$, and reversing the orientation
replaces $X$ by $-X$. These representing half-turns need not be elements of
$\Gamma$.

The product of two half-turns about skew lines translates along their common
perpendicular through twice their distance and rotates through twice their angle.
This follows by expressing each as the product of reflections in two orthogonal
planes, one containing the common perpendicular and the other perpendicular to it.
The two types of reflections commute with one another. Taking the trace gives
\[
 s=A\cdot B=\pm\cosh(d+i\theta),\qquad
 H(s)=h,\qquad H(\zeta)=\tfrac12(|\zeta-1|+|\zeta+1|).
\]
In fact $|\cosh(d+i\theta)\pm1|=\cosh d\pm\cos\theta$. Orientations and complex
conjugation allow $\re s,\im s\ge0$. The nearest-pair condition reads
\begin{equation}\label{nearest}
 H(U\cdot V')\ge H(s)\quad
 (U,V'\in\mathcal A\ \text{distinct as unoriented lines}).
\end{equation}

In the complex line model, on $A^\perp$ a screw motion $T$ generating the
longitudinal action has eigenvalues $w,w^{-1}$. More precisely, on the ordered basis
$B-sA,A\times B$ the operator $U\mapsto A\times U$ has square $-I$.
We take $w$ to be the eigenvalue of $T$ on its $i$-eigenspace. Indeed,
conjugation by a diagonal lift with diagonal entries $\lambda,\lambda^{-1}$
has eigenvalues $\lambda^{\pm2}$ on the transverse plane. Replacing
$T$ by its inverse if necessary gives $|w|=e^\ell>1$. Multiplication by a third-turn about $A$ gives $|\arg w|\le\pi/3$. Write $k=\sqrt3/2$ and
\[
 U=xA+yB+kz(A\times B),\qquad u=A\cdot U=x+sy .
\]
This basis is nonsingular since $s^2\ne1$. In each of the next three comparisons we construct lines in
$\mathcal A$. For two lines known to be distinct, a strict upper bound
below $h$ for $H$ of their dot product contradicts \eqref{nearest}.
It is essential to test distinctness since a word may send a line to itself.

\subsubsection*{Rotations.}
Start with $B$, whose coordinates are $(0,1,0)$. A word in the
two signs $\epsilon=\pm1$ acts by successive applications of
\begin{equation}\label{rot}
 (x,y,z)\longmapsto
 (-y/2-3\epsilon z/4,\ x+3sy/2+3\epsilon sz/4,\ z/2-\epsilon y).
\end{equation}
For a unit vector $A$ the rotation through $\phi$ is
$U\cos\phi+(1-\cos\phi)(A\cdot U)A+\sin\phi(A\times U)$.
Substitute $\phi=\epsilon 2\pi/3$ and use $A\times(A\times B)=sA-B$. Before
interchanging the symbols $A$ and $B$, the resulting triple is
\[
 \big(x+3sy/2+3\epsilon sz/4,\ -y/2-3\epsilon z/4,\
                   -z/2+\epsilon y\big).
\]
The interchange switches the first two entries and negates the last
because $B\times A=-A\times B$, giving \eqref{rot}. Such a substitution takes an
expression made by rotations about these axes to another expression of the same
kind. It requires no symmetry of $\Gamma$. Compare $U$ with $A$ if $u\notin\{-1,1\}$
or $(y,z)\ne(0,0)$.

\subsubsection*{Longitudinal translates.}
Let $R_A$ be the positive third-turn and put $P=T^{-m}R_A^{-j}$, $p=w^m e^{2\pi i j/3}$, $m\ne0$. Then
\begin{equation}\label{screw}
 U\cdot P(B)=su+\tfrac12(1-s^2)
 \big((y+ikz)p+(y-ikz)p^{-1}\big).
\end{equation}
Indeed the $y,z$ coordinates of $P(B)$ are $(p+p^{-1})/2$ and $i(p-p^{-1})/(2k)$,
and its dot product with $A$ is $s$. Here $(A\times B)\cdot(A\times B)=1-s^2$. The
comparison is valid if $u\ne\pm s$, since equality of the unoriented lines would
force $u=\pm s$. It is also valid for the initial $U=B$, since a nonzero translation
along $A$ cannot preserve the disjoint line $B$.

\subsubsection*{Composed motions.}
Put $c=(w+w^{-1})/2$, $b_0=ik(w-w^{-1})/2$, $e_0=-4b_0/3$. The same rotation
formula, with complex sine $(w-w^{-1})/(2i)$, gives
\[
 y'=cy+b_0z,\qquad z'=cz+e_0y,\qquad x'=x+s(y-y')
\]
for $T$. Negate $b_0,e_0$ for $T^{-1}$. Since $B\times(A\times B)=A-sB$,
\[
 R_B^\epsilon(x,y,z)=
 (-x/2+3\epsilon z/4,\ y+3sx/2-3\epsilon sz/4,\ -z/2-\epsilon x).
\]
Compare $R_A^jT^{\pm1}R_B^\epsilon T(B)$ with $A$ or $B$ only when the dot product
avoids $\pm1$. For a final vector $U$ the two dot products are $u$ and
$su+(1-s^2)y$.

For the next lemma the comparisons are tests on complex numbers.
A rotation word is tested against $A$ if $u\ne\pm1$ or
$(y,z)\ne(0,0)$. In \eqref{screw} the test is made for the empty
word or when $u\ne\pm s$. A composed motion is tested against
each of $A,B$ for which the corresponding dot product is different
from $\pm1$. Call these the \emph{valid comparisons}.
They make sense without a discrete group. In the geometric setting
the preceding arguments show that every one of them compares
distinct unoriented lines.

\begin{lem}[Axis comparisons, computer-assisted]\label{a3}
Let $s$ lie in the closed first quadrant, $1.077\le H(s)\le1.62$, and let
\[
 1<|w|\le\exp\!\left(\frac{6\cdot0.91\cdot\vv}{\pi(H(s)-1)}\right),
 \qquad |\arg w|\le\pi/3 .
\]
Suppose that none of the valid comparisons above has dot product
$\zeta$ with $H(\zeta)<H(s)$. Here the first two families use at most
thirteen iterations of \eqref{rot}, including the empty word.
In \eqref{screw} take $1\le |m|\le2$, and in both families involving
$R_A^j$ take $j\in\{-1,0,1\}$. Then $1.10<H(s)<1.17$ and
\[
 \begin{aligned}
 F_1(s)&=27s^3+9s^2-3s+7,\\
 F_2(s)&=9s^3-3s^2-s+3,\\
 F_3(s)&=27s^3-9s^2-27s+1
 \end{aligned}
 \qquad\text{satisfy}\qquad
 F_1(s)F_2(s)F_3(s)=0.
\]
If $F_1(s)F_2(s)=0$, then $\im s>0$.
\end{lem}

\begin{proof}
We give the interval calculations and the proof of coverage in
Appendix~\ref{app3}. For $H(s)\le1.225$ the rotation comparisons
alone leave nine small disks. In six of them the longitudinal
comparisons rule out every $w$. In the other three a specified word
has $H(u)<H(s)$ throughout the disk. Its transverse coefficient $z$
is the product of the indicated cubic and a factor that is nonzero
on that disk. Hence $z=0$ forces an exact polynomial equation.
For $1.225\le H(s)\le1.62$ the simultaneous subdivision in $s,w$
leaves no box. The two calculations overlap at $H(s)=1.225$, so these cases
exhaust the closed interval in the statement.
\end{proof}

\begin{prop}\label{threedone}
The only reduced closed link orbifold with $V\le\vv$
and a label three is $\OO_L$.
\end{prop}
\begin{proof}
Let $f$ and $f'$ be the third-turns represented by
$\tfrac12 I+kA$ and $\tfrac12 I+kB$, respectively.
The discrete group $J=\ang{f,f'}$ is non-elementary.
The two axes have neither a common point nor a common ideal endpoint.
A finite group would fix a point, and a rotation of order three
preserving a pair of ideal points fixes each of them.
The distance bound for two elliptics of order three
\cite[Theorem~6.3, Table~6.2]{GM} gives $d>0.39$.
Only this coarse consequence of the table is used.
Thus $H(s)=\cosh d>1.077$. Lemma~\ref{bounds3} supplies the other
parameter bounds, and \eqref{nearest} precludes every strict improvement.
Lemma~\ref{a3} now applies.

First suppose $F_3(s)=0$. The half-trace of $ff'$ is
$b=(1-3s)/4$. The Chebyshev polynomial of the second kind, defined by
$U_0=1$, $U_1=2b$, $U_{j+1}=2bU_j-U_{j-1}$, satisfies
\[
 64 U_6(b)=F_3(s)(27s^3-45s^2-3s+13).
\]
For a determinant-one matrix $D$ of half-trace $b$, Cayley--Hamilton
gives $D^7=U_6(b)D-U_5(b)I$. Thus $(ff')^7=1$ projectively.
Since the axes are different, $ff'\ne1$. This would give an element
of order seven in $\Gamma$, whereas its finite point stabilizers
have order at most three.

For the other two cases we use the half-turn interchanging the
axes, as in \cite[Lemma~2.26]{Collar} and \cite[Lemma~A.3]{AF}.
Here a formula for this half-turn keeps track of the commutator
parameter, so there is no need to recognize a group by a rounded
distance. Take the lift
\[
 C=\frac{A+B}{\sqrt{2(1+s)}} .
\]
Since $C\cdot C=1$ and $CAC^{-1}=2(C\cdot A)C-A=B$,
the corresponding half-turn $g$ interchanges $f$ and $f'$.
Consequently $J$ is normal of index at most two in $G=\ang{f,g}$,
which is therefore discrete. The trace identity for a commutator
\cite{MR} and $\tr(fg)=-2k(A\cdot C)$ give
\[
 \gamma=\tr[f,g]-2=\tr^2(fg)-3=\tfrac32(s-1).
\]
In particular
\[
 \begin{aligned}
 F_1(1+2\gamma/3)&=8(\gamma^3+5\gamma^2+8\gamma+5),\\
 F_2(1+2\gamma/3)&=\tfrac83(\gamma^3+4\gamma^2+5\gamma+3).
 \end{aligned}
\]
The cubics in parentheses have discriminants $-23$ and $-31$.
Each has just one root in the upper half-plane. These are precisely
the parameters for $G_{3,6}$ and $G_{3,10}$, respectively, in
\cite[Table~1]{GMMR}.

For completeness, the parameter determines the group in this
situation. Diagonalize the lift of $f$ of trace one, with eigenvalues
$\lambda,\lambda^{-1}$ in a fixed order. Write the lift of $g$ as
$\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)$.
Then $\tr(fg)=(\lambda-\lambda^{-1})a$ fixes $a$ up to the
irrelevant sign of the lift. The determinant fixes $bc$, which
is nonzero by non-elementarity. Diagonal conjugation identifies
all such pairs with the same $a$ and $bc$.

Both groups are arithmetic lattices by
\cite[Theorem~8.2 and Table~11]{GMMR}. This uses finite covolume
of the groups themselves, a point also used in
\cite[Examples~A.4 and~A.5]{AF}. Hence $J$ has finite covolume.
As $J\le\Gamma$, the covering volume formula gives $[\Gamma:J]<\infty$,
so $\Gamma$ is arithmetic. Proposition~\ref{arprop} identifies
$\OO$ with $\OO_L$.
\end{proof}

\section{Small subgroups and displacement}\label{small}
The next two sections prove Theorem~\ref{top}. We first explain
how to use the $\log 3$ theorem when one or more of the generators
are involutions. Throughout Sections~\ref{small}--\ref{short}, let $\OO$ be closed
with all labels two and $\Sigma\ne\varnothing$. No small-volume assumption is
imposed until explicitly stated. We write $A=\Ax(a)$ for the axis of a half-turn
$a$. Distinct such axes are disjoint because the finite subgroups have order at most
two. They have no common endpoint at infinity, since their product would then be
parabolic. Put
\[
 L=\log 3,\qquad R=L/2,\qquad \cosh L=5/3,\qquad \tanh R=1/2.
\]

\begin{lem}\label{free}
Let $H$ be a non-elementary subgroup of infinite index in $\Gamma$. If $H=\ang{a,g}$
with $a$ a half-turn and $g$ loxodromic, then $H=C_2*\ZZ$ on these generators. If
$H=\ang{a,b,c}$ for three half-turns, then $H=C_2*C_2*C_2$ on these generators.
\end{lem}
\begin{proof}
In either case let $F$ be the displayed abstract free product and $\rho:F\to H$ the
canonical epimorphism. The free product formula \cite{Serre} gives
$\chi(F)=-1/2$ in both cases. Indeed, the contributions of the factors
are $1/2$ for $C_2$ and zero for $\ZZ$, and each free product subtracts
one. Choose a torsion-free normal subgroup $\Gamma_0$ of finite index
in $\Gamma$ by Selberg's lemma \cite{Sel,Alp} and passage to the normal core. Set
$K=H\cap\Gamma_0$ and $m=[H:K]$.

The subgroup $K$ is finitely generated, non-elementary and of infinite index in the
closed hyperbolic manifold group $\Gamma_0$. Tameness, proved independently by Agol
\cite{AgT} and by Calegari and
Gabai \cite{CG}, together with Canary's covering theorem \cite{Can},
implies that $K$ is geometrically finite or a virtual fiber subgroup.
We use the formulation in \cite[Subgroup Tameness Theorem]{AFW}. In the first case
the absence of parabolics makes it convex cocompact. A compact thickening of the
convex core has nonempty boundary because the index is infinite. Its boundary
surfaces have negative Euler characteristic, since each component of the convex-core
boundary carries an intrinsic
hyperbolic metric \cite[Section~8.5]{Thu}. If the core is a surface,
take the boundary of its regular neighborhood. The Euler characteristic of the core
is half that of its boundary by doubling. In the second case a finite-index subgroup
is a closed hyperbolic surface group. In both cases $\chi(K)<0$. The group $K$ acts
properly and cocompactly
on a convex hyperbolic space or is virtually a closed hyperbolic surface
group. In particular $K$, and hence its finite extension $H$, is word
hyperbolic \cite{BH}.

Take the barycentric subdivision of a sufficiently large Rips complex of $H$
\cite{MS}. It is contractible and finite dimensional with compact quotient. Its
simplex stabilizers fix the simplices pointwise and have order one or two. The
action of $K$ is free. An $H$-orbit with stabilizer of order $s$ splits into $m/s$
orbits of $K$, by normality and torsion-freeness of $K$. Thus
\[
 \chi(K)/m=\sum_{[\sigma]_H}(-1)^{\dim\sigma}/|H_\sigma|
 \ \in\ \tfrac12\ZZ,\qquad \chi(K)\le-m/2 .
\]
This also handles virtual fibers without assuming a compact convex core for them.

Set $F_0=\rho^{-1}(K)$, of index $m$ in $F$. Every torsion element of $F$ is
conjugate into a finite factor. Each such factor maps injectively and $K$ is
torsion-free. Hence $F_0$ is torsion-free and the subgroup theorem for free products
\cite{Serre} makes it free.
Its rank is $r=1-\chi(F_0)=1-m\chi(F)=1+m/2$.
Write $b_i(K)=\dim_{\FF} H_i(K;\FF)$. The noncompact aspherical $3$-manifold $\HH/K$
has zero ordinary third homology. Since $F_0\to K$ is onto,
\[
 r\ge b_1(K)=1-\chi(K)+b_2(K)\ge 1+m/2=r .
\]
Thus $b_2(K)=0$ and the map on first homology is an isomorphism.

It remains to show that the surjection $F_0\to K$ is injective.
We spell out the mod-two argument underlying Stallings' theorem
\cite{Stallings}. For its kernel $D$, the five-term sequence
\cite[Chapter~VII]{Brown} contains
\[
 H_2(K;\FF)\longrightarrow D/[F_0,D]D^2
 \longrightarrow H_1(F_0;\FF)\longrightarrow H_1(K;\FF).
\]
Hence $D=[F_0,D]D^2$. A free group is residually a finite $2$-group.
For a direct proof, send its free generators to $1+X_i$ in the
noncommutative power series ring over $\FF$ (the Magnus expansion,
cf.~\cite{MKS}). In a nonempty reduced word in syllables
$g_{i_1}^{n_1}\cdots g_{i_s}^{n_s}$, adjacent indices differ.
The first positive degree of $(1+X)^{n_j}$ is $d_j$, the largest power
of two dividing $n_j$, also for negative $n_j$. The monomial
$X_{i_1}^{d_1}\cdots X_{i_s}^{d_s}$ occurs with coefficient one, since
omitting a syllable gives fewer than $s$ runs. Truncating above degree
$\sum d_j$ detects the word in the finite $2$-group of units with
constant term one.

If $D\ne1$, choose such a quotient $P$ of $F_0$ with nontrivial image
$E$ of $D$. Then $E=[P,E]E^2$. Put $P_1=P$ and
$P_{i+1}=[P,P_i]P_i^2$. Induction gives $E\subset P_i$ for every $i$,
whereas this series terminates by a central series of $P$ with factors
of order two. Thus $D=1$. Since $\ker\rho\subset F_0$, this proves
the lemma.
\end{proof}

\begin{lem}\label{move}
Let $A,B,C$ be the axes of $a,b,c$, respectively, whenever the
corresponding generator is present. For $x\in A$ in the first case
of Lemma~\ref{free}, $d(x,gx)\ge L$. In the second case, for every $x\in A$ we have
$\max(d(x,B),d(x,C))\ge R$.
\end{lem}
\begin{proof}
We use the $\log 3$ theorem of Culler and Shalen \cite{CS} in the
form of Anderson, Canary, Culler and Shalen \cite[Theorem~6.1]{ACCS}.
At any point the larger displacement of two free generators is at
least $\log 3$. The free groups used here have no parabolics and their quotients are
tame. In $C_2*\ZZ$, the map to $C_2$ sending $a$ to one and $g$ to zero has kernel
freely generated by $g,aga$, by rewriting with coset representatives $1,a$. Their
displacements at $x$ agree. In the three-factor case the map sending all three
letters to one has kernel freely generated by $ab,ac$ with the same transversal.
Their displacements are $2d(x,B)$ and $2d(x,C)$ because $ax=x$ and a half-turn moves
a point twice its distance from its axis.
\end{proof}

If $gA\ne A$ and $\ang{a,g}$ is elementary, then $g$ or $ga$ is a half-turn. Indeed
if $g$ is loxodromic, $a$ must preserve its endpoint pair. Fixing both endpoints
would give $\Ax(g)=A$. Interchanging them gives $aga=g^{-1}$, so $ga$ is a
half-turn. In particular there is a half-turn $c$ with $cp=gp$ for every $p\in A$
and $cA=gA$.

\subsection{A ball centered on the singular set}
Consider the following two conditions.
\begin{itemize}
\item[(P)] Every non-elementary subgroup generated by a half-turn and a loxodromic element has infinite index.
\item[(T)] Every non-elementary subgroup generated by three half-turns has infinite index.
\end{itemize}
If $\pi_1M$ is not virtually cyclic, both conditions hold. In the epimorphism
$\Gamma\to\pi_1M$ of \cite{Arm}, every half-turn maps to the identity. The images in
(P) and (T) are cyclic and trivial, respectively, and the image of a finite-index
subgroup has finite index.

\begin{lem}\label{ball}
Under (P) and (T), each singular component of length $\ell$ gives
\[
 V\ge B(\ell)=\pi\big(\tfrac43\tanh u-u\big),
 \qquad u=\tfrac12\min\{\ell,L\}.
\]
\end{lem}
\begin{proof}
On a lift $A$ of the component, put $I_B=\{x\in A:d(x,B)<R\}$ for each other
singular axis $B$. Let $p_B$ be the common foot on $A$ and take signed arclength $t$
from $p_B$. If $d_0=d(A,B)$ and $\theta$ is the angle after parallel transport, then
\[
 \sinh^2d(x(t),B)=\sinh^2d_0+(\sinh^2d_0+\sin^2\theta)\sinh^2t .
\]
Indeed, in the hyperboloid model project $x(t)$ to the timelike plane of $B$. Its
negative squared norm there is $\cosh^2 d_0\cosh^2t-\cos^2\theta\sinh^2t$, equal to
$\cosh^2d(x(t),B)$. Hence every nonempty $I_B$ is an open interval centered at
$p_B$, with half-length at most $\arsinh(\sinh R/\sinh d_{\min})$, where
$d_{\min}>0$ is the least separation of distinct singular axes.

If $I_B$ and $I_C$ meet for different axes, (T) and Lemma~\ref{move} make
$\ang{a,b,c}$ elementary. The element $ab$ translates along the common perpendicular
of $A,B$. Thus $c$ preserves that line. Its axis cannot coincide with the line,
since it would meet $A$. It is perpendicular to the line, so $p_B=p_C$. Group the
intervals by center. Unions for distinct centers are disjoint open sets. A cover of
the connected line $A$ by them would have a single nonempty group, impossible by the
uniform length bound. Choose $x$ outside the union.

For $g\notin\Stab_\Gamma A$, the elementary case above yields $d(x,gx)\ge2R$. In the
non-elementary case $g$ is loxodromic, since two half-turns generate an elementary
group. Apply (P) and Lemma~\ref{move}. Thus translates of the open ball of radius
$R$ about $x$ by elements
outside $\Stab_\Gamma A$ are disjoint from the ball. It remains to
account for $\Stab_\Gamma A$. Its action on $A$ has kernel $\ang a$, image
$\ell\ZZ$, and no reversal. Restrict to $|t|<u$ in axial coordinates based at $x$ to
avoid translations. The remaining volume is divided by two. Since $\cosh r\cosh
t<\cosh R$ describes the ball and the volume form is $\sinh r\cosh r\dd r\dd\phi\dd
t$, this gives
\[
 V\ge\frac{\pi}{2}\int_{-u}^u
  \big(\cosh^2R/\cosh^2t-1\big)\dd t
 =\pi\big(\tfrac43\tanh u-u\big).
\]
Here $\cosh^2R=4/3$. The derivative in $u$ is positive on $[0,R)$ and vanishes at
$R$. In particular $B(L)=b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{top}\textup{(1)}]
Assume (P) and (T). Choose a closest pair $A,B$ of singular axes at distance $d$,
with feet $p,q$. Drilling all components gives a cusped manifold of volume at most
$Vf(d)$ by \cite[Proposition~4.3]{AF}.

First suppose that $A$ and $B$ project to the same component. If $V<b<0.369$, Cao
and Meyerhoff \cite{CM} give $2.0298<2\vt\le Vf(d)$. Since $0.369 f(0.84)<1.902$, we
have $d<0.84$. Lemma~\ref{ball} gives $\ell<L$. Choose $gA=B$ and right multiply by
a power of a primitive longitudinal translation so that $d(gp,q)\le\ell/2$. The
right triangle gives
\[
 \cosh d(p,gp)\le\cosh d\cosh(\ell/2)
 <\cosh(0.84)\cosh R<1.587<\cosh L .
\]
By (P) and Lemma~\ref{move} the group $\ang{a,g}$ is elementary. Some half-turn
interchanges $A,B$ and hence fixes the midpoint of $[p,q]$. Its axis is distinct
from $A$ and at distance at most $d/2$ from $A$, contradicting minimality. This
proves $V\ge b$ in this case.

Now suppose the components differ and $V\le0.29$. The drilled manifold has at least
two cusps and volume at least $\vo>3.6638$ by \cite{Ag}. If there are more than two,
sufficiently long Dehn fillings on the excess cusps give a two-cusped manifold of
smaller volume by hyperbolic Dehn filling
\cite[Chapter~5]{Thu} and volume decrease \cite{NZ}. Since $0.29 f(0.578)<3.639$, we obtain $d<0.578$. Let $T$ translate primitively along $A$ and adjust its twist $\theta$ by $a$ so that $|\theta|\le\pi/2$. The group $\ang{b_0,T}$, where $b_0$ is the half-turn about $B$, is non-elementary since $b_0$ cannot preserve $A$. For a screw motion of length $\ell$ and twist $\theta$, the hyperboloid inner product at distance $d$ from its axis gives
\[
 5/3\le\cosh d(q,Tq)=
 \cosh\ell\cosh^2d-\cos\theta\sinh^2d\le\cosh\ell\cosh^2d .
\]
The first inequality uses (P) and Lemma~\ref{move}. Since
$\cosh(0.64)\cosh^2(0.578)<1.664$, we get $\ell>0.64$ and $V\ge B(0.64)>0.2911$, a
contradiction.
\end{proof}

\section{Branched covers and the number of components}\label{covers}
We continue to assume that all labels are two. If the full link is
null-homologous modulo two, a double cover branched along it resolves
all the singularities. The next lemma gives a second obstruction to
small volume when the link becomes null-homologous in an unbranched
double cover. We use $\mathrm{PD}$ for Poincar\'e duality and $A[2]$
for the subgroup of an abelian group $A$ killed by multiplication by two.

\begin{lem}\label{four}
If $V<\vw/4$, there is an epimorphism $\psi:\pi_1M\to C_4$ whose reduction modulo
two takes $[\Sigma]$ to one.
\end{lem}
\begin{proof}
Put $A_1=H_1(M;\ZZ)$, $x=[\Sigma]\in A_1/2A_1$ and $u=\mathrm{PD}_M(x)$. If $u=0$,
the meridian criterion \cite[Lemma~3.1]{AF} gives a double manifold cover. If
$u=\alpha^2\ne0$ for $\alpha\in H^1(M;\FF)$, take the ordinary connected double
cover determined by $\alpha$. The class $\alpha$ pulls back to zero. Naturality of
the dual class of a transverse inverse image makes the total lifted link
null-homologous modulo two. A second double cover gives a manifold. In either case
its volume is at most $4V<\vw$, contradicting \cite{GMM,Milley}.

For the integral Bockstein $\beta$ from multiplication by two, exactness gives
$\im\beta=H^2(M;\ZZ)[2]$. The mod-two reduction of $\beta(\alpha)$ is the cup square
$\alpha^2$. Indeed, lift a representative $1$-cocycle to an integer
cochain $c$ with values zero and one. On an ordered $2$-simplex
$[012]$, $(c_{01}+c_{12}-c_{02})/2$ equals $c_{01}c_{12}$, by the
cocycle condition modulo two. This also identifies the reduction of
$\beta$ with the square on the cochain level. By integral and mod-two Poincar\'e duality, $x$ lies outside the image of $A_1[2]$ in $A_1/2A_1$. In a cyclic decomposition of $A_1$, an odd coordinate of $x$ must therefore occur in a free summand or in a cyclic summand of order divisible by four. Indeed on a summand of order twice an odd integer the order-two class maps onto the mod-two quotient. Projecting to the indicated summand and reducing modulo four gives $\psi$.
\end{proof}

\begin{lem}\label{virt}
If a closed connected orientable $3$-manifold $N$ has virtually cyclic fundamental
group mapping onto $C_4$, then $\dim_{\FF}H_1(N;\FF)=1$.
\end{lem}
\begin{proof}
In the finite case, the elliptization theorem (see \cite{AFW})
realizes $\pi_1N$ as a free orthogonal action on $S^3$. A fixed-point-free
orthogonal involution must be $-I$. A Sylow $2$-subgroup thus has a unique
involution and is cyclic or generalized quaternion, by \cite[Theorem~5.3.6]{Rob}. It
surjects onto $C_4$ since its index is odd. The generalized quaternion case is
excluded by its abelianization of exponent two. Restriction of
$\operatorname{Hom}(\pi_1N,C_2)$ to the cyclic Sylow
subgroup is injective, again by odd index. The given quotient yields a nonzero such
homomorphism. In the infinite case the orientable closed $S^2\times\RR$
classification \cite{AFW} gives $S^2\times S^1$ or $\mathbb{RP}^3\#\mathbb{RP}^3$.
The latter has abelianization of exponent two and the former has the asserted
homology.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{top}\textup{(2) and (3)}]
Assume $V<b/2<\min(0.29,\vw/4)$. By part (1) and Lemmas~\ref{four} and~\ref{virt}
the underlying group is virtually cyclic and the reduction $\alpha$ of $\psi$
generates $H^1(M;\FF)$. Choose a component $K$ with $\alpha([K])=1$. If
$J=\Sigma\setminus K$ is nonempty, then $[J]=0$ in $H_1(M;\FF)$ since
$[K]=[\Sigma]$. The meridian criterion gives a homomorphism $\chi:\pi_1(M\setminus
J)\to C_2$ taking each meridian of $J$ to one. Adding the restriction of $\alpha$ if
necessary gives $\chi(K)=1$ without changing the meridian values.

Let $p:N\to M$ be the double cover branched along $J$ determined by $\chi$.
The covering orbifold has trivial isotropy over $J$. Since $\chi(K)=1$, the inverse
image of $K$ is a single circle $\widetilde K$ mapping with degree two. The covering
orbifold thus has one order-two knot and volume $2V<b$. By part (1), $\pi_1N$ is
virtually cyclic. Moreover $p_*:\pi_1N\to\pi_1M$ is surjective. Represent any loop
off $J$ and, if its monodromy is nontrivial, multiply by a based meridian of $J$.
This preserves its class in $M$ and gives a closed lift. Consequently $\pi_1N$ also
surjects onto $C_4$. Lemma~\ref{virt} implies that $p_*$ on mod-two first homology
is an isomorphism between one-dimensional spaces. Since $p_*[\widetilde K]=2[K]=0$,
the lifted knot is null-homologous modulo two. Another double cover gives a manifold
of volume $4V<\vw$, impossible. Thus $J$ is empty, as required.
\end{proof}

\section{Drilling and short displacement}\label{short}
From now through Section~\ref{fields} we consider a hypothetical closed
link orbifold with $V\le\vv$ and nonempty singular set, all of whose
labels are two. By Theorem~\ref{top}, the singular set is one knot $K$, of length
$\ell$, with $[K]\ne0$ modulo two. Write $d$ for the minimum separation of its
distinct lifts. By drilling and \cite{CM},
\begin{equation}\label{dmax}
 2.0298<2\vt\le Vf(d),\qquad \vv f(0.572)<2.0298,\qquad d<0.572.
\end{equation}

We also need to drill axes whose images may be segments with
singular endpoints. In this situation the drilled quotient need not be a
link orbifold. The following version of the cusp estimate allows
a cross section of type $S^2(2,2,2,2)$ as well as a torus.
Compare \cite[Lemma~2.2]{AF}.

\begin{lem}\label{cusp}
Let $Q$ be a noncompact orientable finite-volume hyperbolic $3$-orbifold in which
every finite subgroup of the orbifold group has order at most two. Then $\vol
Q\ge\vt/2$.
\end{lem}
\begin{proof}
Expand a single cusp to first self-contact. In upper half-space take a lift
$B_\infty=\{t\ge1\}$. Its stabilizer contains the planar lattice of translations
$L_0$ with index $k=1$ or $2$, since the point group of an orientable Euclidean cusp
is cyclic and any nontranslation of the cusp group is a finite-order rotation. Write
$A_0$ for the lattice area. The other translates tangent to $B_\infty$ have
Euclidean diameter one. Their base points in $\CC$ are at least one apart. If there
are $m$ classes modulo $L_0$, then $m\ge1$ and the planar disk packing bound
\cite{Bor} gives $A_0\ge m\sqrt3/2$.

Suppose $k=2$, $m=1$ and one base point is $0$. A nontranslation of the cusp group
preserves this class, so composing with a translation gives a half-turn about
$0\infty$. Take $gB_\infty=B_0$. The base point $p$ of $g^{-1}B_\infty$ lies in
$L_0$. Right multiplication of $g$ by translation through $p$ produces a
transformation interchanging $0,\infty$. Its boundary action is $z\mapsto a/z$, a
half-turn fixing a point of $0\infty$. This and the preceding half-turn are distinct
and have a common fixed point, impossible. Thus $m\ge k$. The cusp volume is
$A_0/(2k)\ge\sqrt3/4$. The horoball density bound $\sqrt3/(2\vt)$ of B\"or\"oczky
\cite{Bor} gives the result.
\end{proof}

\begin{lem}\label{near}
For the axis $F$ of every loxodromic element of $\Gamma$ some distinct translate
$F'$ satisfies $\cosh d(F,F')<1.62$.
\end{lem}
\begin{proof}
Suppose otherwise and put $D_0=\arcosh(1.62)$. The open tubes of radius $D_0/2$
around the orbit of $F$ are disjoint. In a finite normal manifold cover $X$ of $\OO$
they project to tubes about a finite geodesic link. Indeed a positive power of the
original translation lies in the covering group, the set of double cosets is finite,
and the disjoint open tubes rule out intersections. This passage to $X$ allows the
projection in $\OO$ to have endpoints where its direction is reversed.

Drill the entire lifted link. Its complement $Y$ carries a complete
finite-volume hyperbolic metric by \cite[Theorem~1.2.1]{Koj}, viewing the
geodesics as marked components of cone angle $2\pi$. The deck group $P$ acts
topologically on the complement. The filling epimorphism $\pi_1Y\to\pi_1X$ is
equivariant up to base paths. An action inducing an inner automorphism upstairs
therefore induces one on $\pi_1X$. Since $P$ acts faithfully by isometries on $X$,
rigidity gives an injection $P\to\operatorname{Out}(\pi_1Y)$. By Mostow--Prasad
rigidity \cite{Mostow,Prasad} we may realize the
outer action by isometries of $Y$. These preserve orientation since
the original maps do, as can be seen on the relative fundamental class
of a compact core with its cusp tori.

We verify the finite-subgroup hypothesis for the resulting quotient $Q$. For either
the original topological action or its isometric realization, the group of all lifts
is an extension of $P$ by $\pi_1Y$. Conjugation identifies this extension with the
preimage of $P$ in $\operatorname{Aut}(\pi_1Y)$. Its kernel is trivial by
faithfulness of the outer action and triviality of the center of $\pi_1Y$, and it
contains all inner automorphisms and maps onto $P$. Thus both extensions agree. In
the topological extension an element is represented by an element of $P$ together
with a path from a base point to its image, modulo endpoint-preserving homotopy.
Filling these paths defines a homomorphism to the corresponding extension for $X$,
namely $\Gamma$, inducing the identity on $P$. The kernel lies in the torsion-free
$\pi_1Y$. Every finite subgroup of the group of $Q$ therefore injects into $\Gamma$.

The lifted link has collar radius at least $D_0/2$. Dividing the
drilling estimate \cite[Proposition~4.3]{AF} on $X$ by $|P|$ and using Lemma~\ref{cusp} gives
\[
 0.5074<\vt/2\le\vol Q\le\vv f(D_0)<0.5042 ,
\]
a contradiction.
\end{proof}

We now show that the alternative to the displacement estimate in
Lemma~\ref{move} actually occurs. The proof uses only pairs of
generators. In particular it does not assume condition~\textup{(T)} of
Section~\ref{small}.

\begin{prop}\label{shortpair}
There exist a half-turn $a\in\Gamma$, a loxodromic $g\in\Gamma$ and $x\in A=\Ax(a)$ with
$[\Gamma:\ang{a,g}]<\infty$ and $d(x,gx)<L$.
\end{prop}
\begin{proof}
Suppose the assertion fails. Lemma~\ref{move} then implies
\begin{equation}\label{hyp}
 d(x,gx)\ge L\quad
 (x\in A,\ g\ \text{loxodromic},\ \ang{a,g}\ \text{non-elementary}).
\end{equation}

Choose nearest axes $A,B$ with feet $p,q$ and half-turns $a,b_0$. We first have
$\ell\ge L$. Otherwise choose $gA=B$ with $d(gp,q)\le\ell/2$ as before. By
\eqref{dmax}, $\cosh d(p,gp)\le\cosh(0.572)\cosh R<5/3$. By \eqref{hyp} a half-turn
interchanges $A,B$, contradicting minimality at the midpoint. Consequently, for any
singular axis $A_i$ and $x\in A_i$, if $d(x,gx)<L$ then
\begin{equation}\label{list}
 g=1,\ a_i,\ c,\ \text{or } ca_i\quad\text{for a half-turn }c.
\end{equation}
This follows from the elementary alternative after Lemma~\ref{move} for elements
moving $A_i$, and from $\ell\ge L$ for elements preserving it.

\smallskip\noindent\emph{A lower bound on $d$.}
Let $F$ be the common perpendicular, coordinatized by $p=0$, $q=d$. The element
$f_0=b_0a$ translates by $2d$ and rotates through an angle $\theta$. Since
$af_0a=f_0^{-1}$, $a_i=f_0^ia$ is a half-turn perpendicular to $F$ at the point
$x_i$ of coordinate $i\,d$ for every integer $i$. By Lemma~\ref{near} choose
$F'=hF\ne F$ with $\cosh D<1.62$, where $D=d(F,F')$. Distinct axes of loxodromics in
a cocompact group cannot share just one endpoint. For example, conjugating the
common endpoint to infinity makes their boundary actions affine, and a nontrivial
commutator would be parabolic. Thus closest points exist, including the case of
intersection.

Suppose $d\le0.19$. Measure coordinates on $F'$ via $h$. Choose lattice points
$x_i,hx_j$ nearest to the two feet, subject to $i,j$ of the same parity and with sum
of absolute errors $s+t\le d$. To do this first round independently. If the parities
differ, replace the larger error $m$ by $d-m$ using the adjacent lattice point. For
$g=hf_0^{(j-i)/2}$ we have $gx_i=hx_j$ and $gF=F'$. Expanding the hyperboloid inner
product from the feet, the transported unit tangents have dot product of absolute
value at most one, so
\[
 \begin{aligned}\cosh d(x_i,gx_i)&\le\cosh D\cosh s\cosh t+\sinh s\sinh t
 \\ &\le\cosh D\cosh(s+t)<1.62\cosh(0.19)<5/3 .\end{aligned}
\]
Since $1,a_i$ preserve $F$, \eqref{list} gives a half-turn $c$ interchanging $F,F'$.
Its axis contains the midpoint $y$ of their shortest segment, or the intersection
point. Put $\rho=d(y,F)$, so $\sinh^2\rho<0.31$. The groups $\ang{c,f_0^n}$ for
$n=1,2$ are non-elementary since $cF\ne F$. With $H_n=\cosh(2nd)$, \eqref{hyp}
applied at $y$ gives
\[
 5/3\le H_n+(H_n-\cos(n\theta))\sinh^2\rho
 <1.31H_n-0.31\cos(n\theta).
\]
For $n=1,2$ this implies $\cos\theta<-0.84$ and $\cos(2\theta)<0.14$, respectively.
But $2\cos^2\theta-1>0.411$. Hence $d>0.19$.

\smallskip\noindent\emph{Separation from adjacent orbit points.}
Let $\mathcal D$ be the closed Dirichlet cell for the point set $\Gamma p$ at $p$.
Its volume is $2V$ because the point stabilizer has order two. We claim that
\begin{equation}\label{adj}
 y\in\Gamma p\setminus\ang{f_0}p,\quad d(p,y)<L
 \quad\Longrightarrow\quad d(f_0^{\pm1}p,y)\ge L .
\end{equation}
By \eqref{list}, $y=cp$ for a half-turn $c$. If $c$ preserves $F$, it acts there as
a reflection since $F$ meets $A$. A reflection center outside $d\ZZ$ is at distance
at most $d/2$ from a lattice point, contradicting minimum axis separation. At a
lattice point the reflection takes $p$ into $\ang{f_0}p$. Thus $cF\ne F$.

Failure of \eqref{adj} gives $g=f_0^{-\epsilon}c$ with $d(p,gp)<L$, $\epsilon=\pm1$.
This $g$ cannot be $1$ or $a$, since it moves $F$. If $g$ is a half-turn then $c$
conjugates $f_0$ to its inverse, again impossible. If $ga$ is a half-turn, so is
$ag=(af_0^{-\epsilon})c$. But $af_0^{-\epsilon}$ is a half-turn and a product of two
half-turns of $\Gamma$ is either the identity or loxodromic. This exhausts
\eqref{list}.

\smallskip\noindent\emph{A convex subset of $\mathcal D$.}
Take Klein coordinates $(\xi,z)\in\RR^2\times\RR$ centered at $p$ with $F$ the
$z$-axis. Equidistant planes are Euclidean planes and $\mathcal D$ is convex. By
\eqref{list}, every other orbit point has distance at least $\min(2d,L)$ from $p$.
Thus $\mathcal D$ contains the Euclidean ball of radius $\min(t,1/2)$, where
$t=\tanh d$. If $t\ge0.4$, the half-volume of the radius-$0.4$ ball gives
\[
 V\ge\pi\big(0.4/(1-0.4^2)-\operatorname{artanh}(0.4)\big)>0.165 .
\]
We may assume $0.185<t<0.4$.

The hyperbolic spheres of radius $R$ at $p$ and $f_0^{\pm1}p$ meet in the circles
$z=\pm t$, $|\xi|^2=1/4-t^2$, respectively. This follows from the bisecting plane at
axial distance $d$ and $\tanh R=1/2$. If a point of either circle were closer to
$y\in\Gamma p$ than to $p$, then $y$ would be at distance less than $L$ from both
centers. By \eqref{adj} it must be $f_0^kp$. But the orthogonal projection of the
circle on $F$ is the midpoint between adjacent points of this progression. No other
member is closer. Convexity now puts the entire cylinder
\[
 |z|\le t,\qquad |\xi|^2\le1/4-t^2
\]
in $\mathcal D$ (Figure~\ref{fig:cell}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=4.05,>=stealth,font=\small]
 \pgfmathsetmacro{\tcut}{0.38}
 \pgfmathsetmacro{\rcut}{sqrt(0.25-\tcut*\tcut)}
 \fill[black!10] (0,0) circle (\tcut);
 \fill[blue!9] (-\tcut,-\rcut) rectangle (\tcut,\rcut);
 \draw[densely dashed] (0,0) circle (0.5);
 \draw[thick] (0,0) circle (\tcut);
 \draw[thick,linkink] (-\tcut,-\rcut) rectangle (\tcut,\rcut);
 \draw[->] (-.79,0) -- (.79,0) node[right] {$z$};
 \draw[->] (0,-.54)--(0,.60) node[above] {$\xi_1$};
 \foreach \a in {-1,1}{
  \foreach \b in {-1,1}{\fill[linkink] (\a*\tcut,\b*\rcut) circle (.011);}
  \draw[thin,dotted] (\a*\tcut,-\rcut)--(\a*\tcut,-.58);
 }
 \fill (0,0) circle (.010) node[above left] {$p$};
 \fill (-.664,0) circle (.010) node[above] {$f_0^{-1}p$};
 \fill (.664,0) circle (.010) node[above] {$f_0p$};
 \node at (-\tcut,-.616) {$-t$};
 \node at (\tcut,-.616) {$t$};
 \draw[->,thin] (.72,.48) node[above] {$\sqrt{1/4-t^2}$} -- (\tcut,\rcut);
 \draw[->,thin] (-.74,.49) node[above] {$B_R(p)$} -- (-.30,.40);
\end{tikzpicture}
\caption{An axial section in the Klein model, drawn for $t=0.38$.
The four marked corners lie on the two circles in $\mathcal D$.
Their convex hull under rotation about $F$ gives the cylinder.
The portions of the central ball outside the cylinder give the last
term of \eqref{cylinder}.}
\label{fig:cell}
\end{figure}

The volume form is $(1-|\xi|^2-z^2)^{-2}\dd^2\xi\dd z$. Integrating radially and
dividing by two gives $\pi\int_0^t((v_0-z^2)^{-1}-(1-z^2)^{-1})\dd z$ with
$v_0=3/4+t^2$. Keep the constant and quadratic terms of the geometric series, whose
remaining coefficients are positive. We can improve this bound using the part of the
central Euclidean
ball of radius $t$ outside the cylinder. On that part the hyperbolic
volume density is at least one. Its extra squared radial width is
$(2t^2-1/4-z^2)_+$, where $a_+=\max(a,0)$. Hence
\begin{equation}\label{cylinder}
 V\ge\pi\left[t(v_0^{-1}-1)+\frac{t^3}{3}(v_0^{-2}-1)
       +\frac23(2t^2-1/4)_+^{3/2}\right].
\end{equation}
On $[0.185,0.35]$ the first term including $\pi$ exceeds $0.1599$. Its derivative
has the sign of $3/16-(5/2)t^2-t^4$, so it suffices to check the endpoints. On the
other intervals use the left endpoint for $t$, the right endpoint for $v_0$ and
$3.14159$ for $\pi$ in \eqref{cylinder}. This gives the following strict lower
bounds.
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\toprule
Left endpoint &0.35&0.36&0.37&0.38&0.39\\
Right endpoint &0.36&0.37&0.38&0.39&0.40\\
Lower bound &0.1636&0.1593&0.1581&0.1587&0.1604\\
\bottomrule
\end{tabular}
\end{center}
Each of these estimates contradicts $V\le\vv$, proving the proposition.
\end{proof}

\section{An involution and the singular graph}\label{graph}
Two subgroups are \emph{commensurable} if their intersection has finite
index in each. Let
\[
 \Lambda=\operatorname{Comm}^+(\Gamma)=
 \{h\in\GL:h\Gamma h^{-1}\text{ is commensurable with }\Gamma\}.
\]
A half-turn normalizing a finite-index subgroup of $\Gamma$ belongs
to $\Lambda$, even if it does not normalize $\Gamma$. Proposition~\ref{arprop} rules
out arithmeticity. The commensurator theorem of Margulis \cite{Mar} therefore makes
$\Lambda$ a discrete lattice containing $\Gamma$ with finite index.

\begin{lem}\label{normal}
If a half-turn $a$ and a loxodromic $g$ generate a finite-index subgroup of
$\Gamma$, there is a half-turn $r\in\Lambda\setminus\Gamma$ with
$rar^{-1}=a$ and $rgr^{-1}=g^{-1}$. Its axis meets $A$ perpendicularly.
\end{lem}
\begin{proof}
The axes of $a,g$ are different by non-elementarity. If they share one endpoint, $g$
and $aga$ share that endpoint and hence both endpoints by the affine argument in
Proposition~\ref{shortpair}. This would make $\ang{a,g}$ elementary. For disjoint
axes take the half-turn about their common perpendicular. For intersecting axes use
the normal to their plane at the intersection. This half-turn reverses both axes and
conjugates $g$ to its inverse. It normalizes the finite-index subgroup, so belongs
to $\Lambda$. The group $\ang{a,r}$ is a Klein four group, which cannot lie in
$\Gamma$.
\end{proof}

\begin{prop}\label{dumbbell}
The index $[\Lambda:\Gamma]$ equals two. In $\mathcal Q=\HH/\Lambda$ the singular
graph consists of two loops joined by an edge, all labelled two. Each loop has
length at least $L$. If $w$ is the length of the joining edge, then $\ell=2w$ and
$\vol\mathcal Q=V/2\le0.0786$.
\end{prop}
\begin{proof}
Use Proposition~\ref{shortpair} and Lemma~\ref{normal}. The lattice $\Lambda$ is
nonarithmetic because it is commensurable
with $\Gamma$. By the classification of the two smallest covolumes in the orientable case
\cite{GM,MM}, and arithmeticity of the smallest lattice,
$v(\Lambda)>0.0408$. Thus $[\Lambda:\Gamma]\le3$. The Klein four group $\ang{a,r}$ acts on the cosets with stabilizers of order at most two. Each orbit has even cardinality. The index is therefore two, and $\Gamma$ is normal.

Let $\tau$ be the isometric involution on $\OO$ induced by $r$. It reverses $K$
because $r$ reverses $A$. Every finite subgroup of $\Lambda$ has order at most four,
and its intersection with $\Gamma$ has order at most two. The only nontrivial
possibilities are $C_2,C_4$ and $V_4=C_2\times C_2$. An order-four element has
square in $\Gamma$, so its axis projects to $K$ and it induces $\tau$ fixing $K$
pointwise, impossible. All vertices thus have group $V_4$, with exactly one
nonidentity element belonging to $\Gamma$.

Theorem~\ref{top}(3) gives a virtually cyclic $\pi_1M$ with a
quotient $C_4$, so Lemma~\ref{virt} gives $\dim_{\FF}H_1(M;\FF)=1$.
On $K$ the involution has two fixed points $P_1,P_2$. If they were joined by a path
$\eta$ in the fixed set, let $\gamma$ be one of the arcs from $P_1$ to $P_2$ in $K$.
The sum of the class of $\gamma\eta^{-1}$ and its image under $\tau$ would be $[K]$
modulo two. Yet $\tau_*$ is the identity on the one-dimensional $H_1(M;\FF)$, making
that sum zero. This contradicts $[K]\ne0$.

The fixed set on $M$ is a union of circles. At a regular fixed point this follows
from the rotation model. At a singular fixed point write the local model as
$\RR\times\CC$ modulo $(s,z)\mapsto(s,-z)$. In the quotient coordinates $(s,z^2)$
the other half-turn acts as $(s,z^2)\mapsto(-s,\ol{z}^2)$ after choosing the
transverse direction. Thus the action is locally linear there as well. By Poincar\'e
duality the total mod-two Betti number of $M$ is four. Smith's inequality
\cite{Bredon} bounds the total Betti number of the fixed set by four. There are
exactly two circles, one through each $P_i$. The image of $K$ joins their images and
has length $\ell/2$. Isotropy in the quotient arises only from the original singular
set and the fixed set of $\tau$, giving the graph in Figure~\ref{fig:graph}, where
$C_i$ denotes the
fixed circle containing $P_i$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=stealth,line width=.82pt]
 \draw[linkink] (0,0) ellipse (1.15cm and .70cm);
 \draw (-1.15,0) .. controls (-2.38,.98) and (-2.38,-.98) .. (-1.15,0);
 \draw (1.15,0) .. controls (2.38,.98) and (2.38,-.98) .. (1.15,0);
 \node[linkink] at (0,.99) {$K$};
 \node at (-1.85,.69) {$C_1$};
 \node at (1.85,.69) {$C_2$};
 \foreach \x/\j in {-1.15/1,1.15/2}{
   \fill (\x,0) circle (1.6pt);
   \node[below] at (\x,-.12) {$P_{\j}$};
 }
 \draw[->,thin] (2.49,0)--(3.98,0) node[midway,above] {$/{\langle\tau\rangle}$};
 \begin{scope}[shift={(6.3,0)}]
 \draw[linkink] (-1.05,0)--(1.05,0);
 \draw (-1.05,0) .. controls (-2.47,1.18) and (-2.47,-1.18) .. (-1.05,0);
 \draw (1.05,0) .. controls (2.47,1.18) and (2.47,-1.18) .. (1.05,0);
 \foreach \x/\j in {-1.05/1,1.05/2}{
   \fill (\x,0) circle (1.6pt);
   \node[below] at (\x,-.11) {$\bar P_{\j}$};
 }
 \node[above,linkink] at (0,0) {$w=\ell/2$};
 \node at (-1.79,.75) {$\ge\log 3$};
 \node at (1.79,.75) {$\ge\log 3$};
 \end{scope}
 \node at (0,-1.15) {In $M$};
 \node at (6.3,-1.15) {In $|\mathcal Q|$};
\end{tikzpicture}
\caption{The involution fixes $C_1$ and $C_2$ pointwise and exchanges
the two arcs of $K$ between $P_1$ and $P_2$. All edges on the right
have order two. The drawing records incidence only and specifies no
ambient embedding.}
\label{fig:graph}
\end{figure}

Lift a loop to the segment between consecutive vertices $P,P'$ on a half-turn axis
$U$. The unique $\Gamma$-axes $A,A'$ through its endpoints are perpendicular to $U$,
with common perpendicular $[P,P']$. The vertices project to the same vertex. A map
in $\Lambda$ from $P$ to $P'$ can be right multiplied by a stabilizer element
outside $\Gamma$ to obtain $g\in\Gamma$ with $gP=P'$ and $gA=A'$. If $g$ is a
half-turn or $\ang{a,g}$ is elementary, $g$ or $ga$ interchanges the axes. If the
group has finite index, Lemma~\ref{normal} gives a half-turn $gr$ doing so, since
$(gr)^2=1$ and $rA=A$. Any such half-turn reverses $U$ and fixes the midpoint of
$[P,P']$. Together with the half-turn about $U$ it would produce an interior vertex.
Thus the non-elementary infinite-index case is forced and Lemma~\ref{move} gives
$d(P,P')\ge L$. The argument applies to both loops.
\end{proof}

\section{The minimum vertex displacement}\label{vertex}
Call the axes of half-turns in $\Gamma$ \emph{bridge axes}. Each vertex lift $P$
lies on exactly one such axis $A_P$. Vertices along a bridge axis occur at spacing
$w$, alternating between the two vertex orbits. Indeed the stabilizer at either
endpoint reverses the bridge axis, continuing the segment by reflection. Define
\[
 2\delta=\min\{d(P,gP):P\ \text{a vertex lift},\
         g\in\Lambda,\ gA_P\ne A_P\},\qquad S=\sinh\delta .
\]
There are two vertex orbits and the action is proper. This gives a positive attained
minimum. As in Proposition~\ref{dumbbell}, the minimum may be taken with
$g\in\Gamma$.

\begin{lem}\label{bridge}
If $S\ge0.36$, then $w>0.442$.
\end{lem}
\begin{proof}
Suppose $w\le w_0=0.442$. For nearest bridge axes $A,B$ with feet $p,q$, choose
$g\in\Gamma$ with $gA=B$ and $d(gp,q)\le w$, using $\ell=2w$. Then
\[
 \cosh d(p,gp)\le\cosh(0.572)\cosh(0.442)<5/3.
\]
The elementary alternative would give a half-turn in $\Gamma$ interchanging $A,B$,
impossible at their midpoint. The infinite-index case contradicts Lemma~\ref{move}.
In the remaining case Lemma~\ref{normal} gives a half-turn $t_0=gr$ of $\Lambda$
interchanging $A,B$. Its axis contains the midpoint $m$ of $[p,q]$. Choose a vertex
$P$ on $A$ within $w/2$ of $p$. Since $t_0A=B$,
\[
 \delta\le d(P,\Ax(t_0))\le d(P,m),\qquad
 \cosh\delta\le\cosh(d/2)\cosh(w/2).
\]
Writing $D=\cosh d$ gives
\[
 D\ge D_*=\frac{2(1+0.36^2)}{\cosh^2(w_0/2)}-1>1.15235.
\]

Use the estimate in the proof of \cite[Proposition~4.3]{AF} before substituting the
tube-density bound. The entire lifted link in a finite manifold cover has the same
full family of axes in $\HH$, so its maximum common collar radius is exactly $d/2$.
The tube volume divided by the covering degree is $\pi(2w)\sinh^2(d/2)/2=\pi
w(D-1)/2$. For the drilled manifold $N$ this gives
\begin{equation}\label{drill}
 \vol N\le\frac{D^3}{(D^2-1)^{3/2}}
 \left(V+\frac{\pi w}{2}(1-1/D)\right).
\end{equation}
This increases in $w$ and decreases in $D$ for $1<D<2$. Indeed the logarithmic
derivative of the second coefficient $D^2(D-1)/(D^2-1)^{3/2}$ is $(D-2)/(D(D^2-1))$.
We are in this range by \eqref{dmax}. Substitution of $\vv,w_0,D_*$ bounds
\eqref{drill} by less than $2.0291$, contradicting $\vol N\ge2\vt>2.0298$.
\end{proof}

\begin{lem}\label{packing}
We have $2\delta<0.772$ and $S<0.396$.
\end{lem}
\begin{proof}
Suppose $2\delta\ge l=0.772$. Then $S\ge\sinh(0.386)>0.36$ and Lemma~\ref{bridge}
gives $2w>l$. On the same bridge axis distinct vertices of one orbit are at distance
at least $2w$. On distinct bridge axes they are at distance at least $2\delta$.
Therefore the orbit of a single vertex gives a packing of balls of radius $l/2$,
with Dirichlet volume $4\vol\mathcal Q$.

Let $T(l)$ denote the volume of the regular hyperbolic tetrahedron of edge length
$l$, let $\theta$ be its dihedral angle and $\Omega$ its solid angle at a vertex.
The face cosine law gives $\cos\alpha=\cosh l/(1+\cosh l)$ for the plane angle
$\alpha$. Applying the spherical cosine law to the vertex link gives
\[
 \cos\theta=\frac{\cos\alpha}{1+\cos\alpha}=\frac{\cosh l}{1+2\cosh l},
 \qquad \Omega=3\theta-\pi .
\]
The four sectors at its vertices have total volume $\Omega/\pi$ times that of a
ball. The simplex density bound \cite{Bor} yields
\begin{equation}\label{dens}
 \vol\mathcal Q\ge \frac{\pi T(l)}{4\Omega}.
\end{equation}
The Schl\"afli differential formula \cite[Theorem~3.20]{CHK},
specialized to the six equal edges, gives $\dd T=-3l\dd\theta$.
Integrating with $T(0)=0$ gives
\[
 T(l)=\int_0^l
 \frac{3x\sinh x}{(1+2\cosh x)\sqrt{(1+\cosh x)(1+3\cosh x)}}\dd x .
\]

We give a polynomial estimate to avoid numerical quadrature. On $[0,l]$ put $y=\cosh
x-1$. The Taylor terms starting at $x^6/720$ have successive ratios at most
$l^2/56$, whence $y\le x^2/2+x^4/24+x^6/700$. The denominator of the integrand is at
most
\[
 3\sqrt8(1+2y/3)(1+5y/8)
 \le 3\sqrt8(1+31y/48)^2
\]
by two applications of the arithmetic-geometric mean inequality. Set
$u=(31/48)(x^2/2+x^4/24+x^6/700)$. Then $0\le u<0.21$. The first six terms of the alternating series of $(1+u)^{-2}$ give a positive lower bound, since successive absolute terms have ratio at most $2u$. Thus
\[
 T(l)\ge \frac1{2.82843}\int_0^l
 (x^2+x^4/6+x^6/120)\sum_{j=0}^5(-1)^j(j+1)u^j\dd x
 >0.0460886.
\]
For an explicit rational evaluation, let $c_1=1/2,c_2=1/24,c_3=1/700$ and
$a_1=1,a_2=1/6,a_3=1/120$. The integral before division equals
\[
 \sum_{j=0}^5(j+1)(-31/48)^j
 \sum_{\substack{r,s,t\ge0\\r+s+t=j}}\frac{j!\,c_1^r c_2^s c_3^t}{r!s!t!}
 \sum_{i=1}^3 a_i\frac{l^{2(i+r+2s+3t)+1}}{2(i+r+2s+3t)+1}.
\]
The cosine series through degree twenty at $1.20027$ is an upper bound below $\cosh
l/(1+2\cosh l)$, using the positive Taylor terms of $\cosh l$ through degree twelve.
Hence $\theta<1.20027$. Equation~\eqref{dens} gives $\vol\mathcal Q>0.07882$,
contradicting Proposition~\ref{dumbbell}. Finally $\sinh(0.386)<0.396$.
\end{proof}

\begin{lem}\label{finiteH}
For some vertex lift $P$ and half-turn $t\in\Lambda$ we have $tA_P\ne A_P$ and
$d(P,\Ax(t))=\delta$. Its axis is ultraparallel to each of the three axes through
$P$. The group $H=\ang{\Lambda_P,t}$ has finite index in $\Lambda$.
\end{lem}
\begin{proof}
Choose a minimizing pair $P,g$ with $g\in\Gamma$. Write $A=A_P$ and let $a$ be its
half-turn. If $g$ or $ga$ is a half-turn, take it for $t$. In either case
$tP=gP$ and $tA=gA$, since $aP=P$ and $aA=A$. This includes the elementary case. The non-elementary infinite-index case is impossible by $2\delta<L$ and Lemma~\ref{move}. Otherwise Lemma~\ref{normal} gives $k$ reversing $A$ at a vertex $P_0$ and inverting $g$. The displacement function $D(x)=d(x,gx)$ on $A$ is convex by nonpositive curvature \cite[Chapter~II.2]{BH}. It satisfies $D(kx)=d(x,g^{-1}x)=D(x)$. Thus $D(P_0)\le D(P)$. Since the minimum includes both vertex types, equality holds. Replacing $P$ by $P_0$ and taking $t=gk$ proves the first assertion.

If $\Ax(t)$ meets $A$, the local group forces coincidence or orthogonality, so
$tA=A$. An intersection with another axis $U$ through $P$ would either occur at $P$
or give another vertex at distance at least $L$ along $U$ by
Proposition~\ref{dumbbell}. In the latter case orthogonality makes that distance
precisely $\delta$, impossible. Coincidence with $U$ would fix $P$. A single common
ideal point would yield a parabolic product. Hence the axes are ultraparallel.

A finite $H$ would fix $P$, the unique fixed point of $\Lambda_P$. An infinite
elementary $H$ would preserve a line. The nearest point of that line to $P$ is fixed
by $\Lambda_P$, so the line passes through $P$, and its direction must be a common
eigendirection of the three half-turns. These are exactly their three axes. None is
preserved by $t$.

Write $\Lambda_P=\ang{a,r}$ with $r\notin\Gamma$. If $t\notin\Gamma$, then
$H\cap\Gamma=\ang{a,tr}$, since $r$ normalizes the right side by $r(tr)r=(tr)^{-1}$
and the right side has index two. The product $tr$ is loxodromic and moves $P$ by
$2\delta<L$. If $t\in\Gamma$, we obtain $H\cap\Gamma=\ang{a,t,rtr}$ by the same
index argument. The last two axes have distance $\delta<R$ from $P$. In both cases
the intersection is non-elementary as a finite-index subgroup of $H$.
Lemma~\ref{move} excludes infinite index in $\Gamma$, proving the claim.
\end{proof}

\section{Quaternion coordinates and short words}\label{quat}
We now turn the lower bound on displacement into inequalities for
words. A word that preserves the bridge axis is an exception to the
displacement bound. The support of its quaternion coordinates detects
when this exception is impossible.

\subsection{Normalization}
Move $P$ to the standard origin in the Hermitian matrix model of $\HH$. Choose lifts
of its three half-turns represented by
\[
 e_1=\begin{pmatrix}i&0\\0&-i\end{pmatrix},\qquad
 e_2=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad e_3=e_1e_2.
\]
They satisfy $e_i^2=-1$ and the cyclic quaternion relations. The half-turn from
Lemma~\ref{finiteH} is represented by
\[
 t=xe_1+ye_2+ze_3,\qquad x^2+y^2+z^2=1 .
\]
We write $x_1=x,x_2=y,x_3=z$. Conjugation by $e_i$ negates the other two components.
Negating the lift of $t$ negates all three. Thus we may permute the orthogonal axes,
adjust signs and take complex conjugates to arrange
\begin{equation}\label{range}
 |x|\le|y|\le|z|,\qquad \re x,\im x,\re y\ge0.
\end{equation}
In particular the choice of sign of $z$ is free. For a lift $q=q_0+\sum_{i=1}^3q_i
e_i$ of determinant one put $m(q)=\norm{\im q}_2$, taking all four coordinates. The
determinant is $\sum q_i^2$ and
\begin{equation}\label{origin}
 \tr(q)=2q_0,\qquad \cosh d(P,qP)=\tfrac12\tr(qq^*)=\sum |q_i|^2=1+2m(q)^2 .
\end{equation}
The last equality follows by taking the real part of the determinant equation. Hence
$m(t)=S$, and $|x|^2+|y|^2+|z|^2=1+2S^2$.

\subsection{Restrictions on individual coordinates}
For $n\ge 0$ let $T_n$ denote the Chebyshev polynomial characterized
by $T_n(\cos u)=\cos(nu)$. The \emph{half-trace} of a chosen lift is
one half of its matrix trace. All the inequalities below are invariant
under changing that lift by a sign.

\begin{lem}\label{trace}
The following conditions hold for every word $q$ in $t,e_1,e_2,e_3$.
\begin{enumerate}
\item If at least three coordinates are nonzero, then $m(q)\ge S$.
\item For any coordinate $b=q_i$, $|b|<0.202$ implies $b=0$. If $b\ne0$ and at least one other coordinate is nonzero, then for all $n\ge1$,
\begin{equation}\label{gap}
 |T_n(b)^2-1|>0.172125 ,
\end{equation}
where $T_n$ is the Chebyshev polynomial of the first kind.
\end{enumerate}
\end{lem}
\begin{proof}
An element preserving a coordinate axis commutes or anticommutes with its
representing $e_i$, so its support is contained in $\{0,i\}$ or the complementary
pair. This follows by expanding $qe_i=\pm e_iq$. Thus a word with three nonzero
coordinates moves the bridge axis, proving the first part.

For the second, let $h$ be any loxodromic element of $\Lambda$. Its square is in
$\Gamma$. Apply Lemma~\ref{near} to its axis $F$, giving a conjugate $h'$ with
different axis $F'$ at distance $D$ satisfying $\cosh D<1.62$. Their subgroup is
non-elementary. Denote the complex distance by
$d_{\CC}(F,F')=D+i\theta$, with $\theta$ the angle between the
parallel-transported tangents. For intersecting lines $D=0$ and
$\theta$ is the angle at the intersection. Let $\beta=|\tr^2 h-4|$. For two loxodromics $h,h'$ the trace identity is
\[
 4(\tr[h,h']-2)=(\tr^2 h-4)(\tr^2 h'-4)\sinh^2 d_{\CC}(F,F').
\]
Indeed write the two lifts as $a+bU,c+dV'$ with unit line vectors. The trace of the
product is $2(ac-bd\,U\cdot V')$. Substitution in the Fricke identity \cite{MR}
$\tr[h,h']=\tr^2h+\tr^2 h'+\tr^2(hh')-\tr h\tr h'\tr(hh')-2$
and $a^2+b^2=c^2+d^2=1$ gives the formula. Since
$|\sinh(D+i\theta)|^2=\sinh^2D+\sin^2\theta$, J{\o}rgensen's inequality \cite{Jor}
gives
\[
 1\le\beta+|\tr[h,h']-2|<\beta+\tfrac14(1.62)^2\beta^2 .
\]
At $\beta=0.6885$ the right side is less than $0.99952$, so $\beta>0.6885$.

Right multiplication by $e_i$ realizes $-q_i$ as a half-trace for $i>0$. If the
coordinate is nonzero and another coordinate is nonzero, the corresponding isometry
is neither a half-turn nor the identity. Since these are the only finite-order
possibilities and the lattice is cocompact, it is loxodromic. Its $n$th power has
half-trace $T_n(\pm b)$ by Cayley--Hamilton, proving \eqref{gap}. For $0<|b|<0.202$
a sole nonzero coordinate is impossible by the determinant. Taking $n=2$ gives
$4|b|^2|b^2-1|<4(0.202)^2(1+0.202^2)<0.172125$, a contradiction.
\end{proof}

In particular $te_i$ is loxodromic by Lemma~\ref{finiteH}, so $x_i\ne0$ and
$4x_i^2\ne1$, the latter excluding an element of order three. Thus \eqref{gap}
applies to the following quantities up to sign.
\begin{equation}\label{early}
 x_i,\qquad 2x_ix_j,\qquad (4x_i^2-1)x_j\qquad (i\ne j).
\end{equation}
To see this, $te_it=e_i-2x_i t$ has $j$th coefficient $-2x_ix_j$, with the remaining
off-diagonal coefficient nonzero. The $i$th coefficient of $te_ite_jt$ equals
$(4x_i^2-1)x_j$, while its scalar coefficient is $\pm x_k$, for $k$ different from
$i,j$. Indeed $e_ie_j=\pm e_k$ and $te_jt=e_j-2x_jt$. These identities give both
coefficients by expansion.

\subsection{A second vertex on the same axis}
If a short word has four nonzero coordinates, the symmetry in
Lemma~\ref{normal} furnishes a vertex different from $P$. Comparing the
displacements at the two vertices imposes a restriction on a pair of
coordinates. We allow all six pairs because the normalization
\eqref{range} forgets which of the three axes is the bridge axis.

\begin{lem}[A constraint on pairs of coordinates]\label{pair}
Suppose $S\ge0.36$, all coordinates of $q$ are nonzero and $m(q)<1/\sqrt3$. Put
$D=2(m(q)^2-S^2)$. For at least one of the six unordered pairs $u,v$ of coordinates,
writing $B=|u|^2+|v|^2$ and $J=2|\im(u\ol v)|$, one has
\begin{equation}\label{pairs}
 0.294 B\le D,\qquad J\ge0.708 B,\qquad J^2\le 2DB .
\end{equation}
\end{lem}
\begin{proof}
Right multiplication by a stabilizer element outside $\Gamma$ if needed puts $q$ in
$\Gamma$ and only permutes and changes signs of its coordinates. Relabel the bridge
axis as the first coordinate axis $A$. The word moves $A$, and neither $q$ nor
$qe_1$ represents a half-turn. Thus $\ang{e_1,q}$ is non-elementary.
Equation~\eqref{origin} gives $d(P,qP)<L$, so Lemma~\ref{move} forces finite index.
Lemma~\ref{normal} supplies a half-turn $k$ reversing $A$ at a vertex $P'$ such that
$qk$ is a half-turn. Write $d(P,P')=|j|w$ for $j\in\ZZ$. If $j=0$, then $k$ is one
of the stabilizer half-turns and $qk$ would have a nonzero scalar coefficient. Thus
$j\ne0$.

Anticommutation with $e_1$ gives $k=(0,0,k_2,k_3)$ in the chosen frame. Then
$k_2^2+k_3^2=1$ and $|k_2|^2+|k_3|^2=\cosh(2jw)$ by \eqref{origin}. The scalar
coefficient of $qk$ vanishes, so $(q_2,q_3)=\lambda(-k_3,k_2)$. For this pair put
$C=|q_2^2+q_3^2|$. Consequently
\[
 C=|\lambda|^2=B\operatorname{sech}(2jw),\qquad J^2=B^2-C^2.
\]
The second identity follows on expanding the squares.

Translate the frame from $P$ to $P'$ along $A$. Conjugation by $\cosh(jw/2)+i
e_1\sinh(jw/2)$ or its inverse fixes the first two coefficients and acts on the last
two by a complex orthogonal matrix of determinant one. Such a matrix commutes with
the quarter-turn $(v_2,v_3)\mapsto(-v_3,v_2)$. In the new frame $k$ fixes the
origin, so its last two coordinates form a real unit vector by \eqref{origin}. The
squared Hermitian norm of the last two coordinates of $q$ becomes $|\lambda|^2=C$.
Since $q$ still moves $A$, the definition of $\delta$ at $P'$ gives
\[
 S^2\le\sinh^2(d(P',qP')/2)=m(q)^2-(B-C)/2.
\]
Thus $B-C\le D$. Lemma~\ref{bridge} gives $2|j|w>0.884$. The bounds
$1-\operatorname{sech}(0.884)>0.294$ and $\tanh(0.884)>0.708$ give the first two
inequalities. Finally $J^2=(B-C)(B+C)\le2DB$. Undoing the signed permutation
preserves the three inequalities for the corresponding pair.
\end{proof}

\section{Exceptional trace fields}\label{fields}
The gap in Lemma~\ref{trace} allows a small coordinate to vanish.
Consequently the gap alone cannot rule out a parameter where several
short words simultaneously have zero coordinates. We single out three
pairs of such equations. In each case they force arithmeticity. We
begin with a specialization of the arithmeticity criterion
\cite[Theorems~5.3 and~5.4]{Reid}.

\begin{prop}\label{fieldprop}
Suppose $H=\ang{e_1,e_2,e_3,t}$ is a lattice, and write
\[
 X=4x^2,\qquad Y=4y^2,\qquad Z=4z^2=4-X-Y,\qquad k=\mathbb Q(X,Y,Z).
\]
If $X,Y,Z$ are algebraic integers, $k$ has exactly one complex place and all three
numbers are positive at every real embedding of $k$, then $H$ is arithmetic.
\end{prop}
\begin{proof}
Let $H^{(2)}$ be the subgroup generated by squares. The quotient $H/H^{(2)}$ is
finitely generated of exponent dividing two, hence finite and abelian. In particular
$H^{(2)}$ has finite covolume. Compute its ordinary trace field using all lifts to
$\mathrm{SL}_2(\CC)$. A trace of a product of squares is a polynomial in $x,y,z$
with integer coefficients, since the inverse of a generating half-turn lift is its
negative. Negating $x$ alone is implemented by conjugation by $e_1$ together with
changes of signs of the generating lifts. The signs disappear in the squares. The
same holds for $y,z$. Averaging over the eight choices expresses the trace in
$\mathbb Q(x^2,y^2,z^2)$. Conversely $\tr((te_i)^2)=4x_i^2-2$ gives all three
generators of $k$.

Each $2x_i$ is an algebraic integer. The relations $te_i+e_it=-2x_i$ and $t^2=-1$
move all occurrences of $t$ to the right, reducing any word to an algebraic-integer
linear combination of $1,e_i,t,e_it$. Their traces are algebraic integers. At a real
embedding extend the embedding to the field of the coordinates. Each $x_i$ becomes
real by positivity, so every generator becomes a real unit quaternion. Its products
have traces of absolute value at most two. Equality for a real unit quaternion
forces the element to be $\pm1$, and injectivity of the embedding gives a
projectively trivial element in the original group. The trace criterion
\cite[Theorem~5.4]{Reid} applies to $H^{(2)}$. Arithmeticity passes to the finite
extension $H$.
\end{proof}

\subsection{Five coordinates of short words}
For the following calculation put $W_i=te_{i+1}$, $i=0,1,2$. A digit string
$i_1\cdots i_n$ means $W_{i_n}\cdots W_{i_1}$. Write $(w)_j$ for coordinate $j$,
with $j=0$ the scalar coordinate. We use five numbers.
\begin{align*}
 A_0&=(0011)_0=(XY-X-Y+2)/2,\\
 A_1&=(11102020)_2=-2yz(X^2+XY-3X+1),\\
 A_2&=(10010022)_2=2xz(XY-Y-1),\\
 A_3&=(10010022)_3=2xy(X-1)(X^2+XY-5X-2Y+5),\\
 A_4&=(2011101110)_1=-2xy\big((XY-1)(Y-2)^2-1\big).
\end{align*}
Compute the products in the ring $\ZZ[x,y,z]/(z^2-1+x^2+y^2)$ as follows. Start with
$(a,u)=(1,0)$ and, reading the digits from the left, take
\[
 (c,v)=(-x, (0,z,-y)),\quad (-y,(-z,0,x)),\quad
            (-z,(y,-x,0))
\]
for digits $0,1,2$, respectively. Replace $(a,u)$ by $(ca-v\cdot u,cu+av+v\times
u)$, reducing $z^2$ after each step. This is left multiplication by $W_i$. For
example $W_i^2=-1-2x_{i+1}W_i$ and the scalar part of $W_1W_0$ is $2xy$. Expanding
$W_1^2W_0^2$ gives $1-2x^2-2y^2+8x^2y^2=A_0$. For the longer rows the same
recurrence gives the following shorter products, where $F=X^2+XY-5X-2Y+5$.
\[
\begin{array}{ll}
 (20)_0=2xz,& (1110)_2=2yz,\\
 (111020)_2=-2xy(X+Y-3),&(100)_0=-y(X-1),\\
 (10022)_2=-4xyz,&(10022)_3=-xF,\\
 (22)_2=2xz,&(22)_3=0,\\
 (0111)_0=2xy(Y-2),&(20)_1=-2xy,\\
 (201110)_1=-(Y-2)(XY-1)/2.&
\end{array}
\]
Indeed each row is obtained using $W_i^2=-1-2x_{i+1}W_i$ and
$W_i^3=(4x_{i+1}^2-1)W_i+2x_{i+1}$. For any block $B$ the word matrix satisfies
$B^2=2B_0B-1$ by Cayley--Hamilton. Applying this to the consecutive repeated blocks
$20$, $100$ and $0111$, respectively, gives
\begin{align*}
 A_1&=2(20)_0(111020)_2-(1110)_2,\\
 A_j&=2(100)_0(10022)_j-(22)_j\quad(j=2,3),\\
 A_4&=2(0111)_0(201110)_1-(20)_1.
\end{align*}
Substitution gives the factorizations above.

\begin{lem}\label{exception}
For the group in Lemma~\ref{finiteH}, none of the three pairs
$(A_0,A_1),(A_2,A_3),(A_0,A_4)$ has both absolute values less than $0.202$.
\end{lem}
\begin{proof}
By Lemma~\ref{trace}, both entries of such a pair must vanish. Since $xyz(X-1)\ne0$,
remove those factors. In the first case subtract the two polynomial equations to
obtain $Y=-X^2+2X+1$. In the second case substitute $XY=Y+1$ in the other equation,
giving $Y=X^2-5X+6$. Substituting back gives the following two possibilities with
the same cubic:
\[
 \begin{array}{c|cc}
 &X&Y\\ \hline
 (A_0,A_1)&s&-s^2+2s+1\\
 (A_2,A_3)&s+1&s^2-3s+2
 \end{array}
 \qquad s^3-3s^2+2s-1=0 .
\]
There is no rational root. The discriminant is $-23$ and the unique real root lies
in $(2.32,2.33)$ by sign change. In the first row $0.23<Y<0.26$ at this root and
$X+Y<4$. In the second row $0.42<Y<0.44$ and $X+Y<4$. These inequalities follow from
monotonicity on the indicated interval. Thus all three coordinates $X,Y,Z$ are
positive at the real embedding.

In the third case $(X-1)(Y-1)=-1$ and $(XY-1)(Y-2)^2=1$. Substitute $Y=(X-2)/(X-1)$
and multiply the second equation by $(X-1)^3$. This gives
\[
 p(X)=X^4-4X^3+4X^2-3X+1=0,\qquad
 Y=-X^3+3X^2-X+3 ,
\]
where the second equality follows from $(X-1)(-X^3+3X^2-X+3)-(X-2)=-p(X)$. Modulo
two, $p$ becomes $s^4+s+1$, which has no linear factor and is not divisible by
$s^2+s+1$, the only monic irreducible quadratic. Thus $p$ is irreducible. Its
discriminant is $-331$, hence it has two real roots and one nonreal pair. Sign
changes locate the real roots in $(0.54,0.55)$ and $(2.94,2.96)$. The function
$(s-2)/(s-1)$ is positive and increasing on each interval. At either right endpoint
the sum of the argument and the function value is less than four, proving positivity
of $Z$ as well.

In all three cases $k=\mathbb Q(X)$ has one complex place. The displayed polynomial
expressions show integrality. The chosen embedding cannot be real since real $x,y,z$
would give $m(t)=0$. By Proposition~\ref{fieldprop} the finite-index subgroup $H$ is
arithmetic, contradicting Proposition~\ref{arprop} for its commensurable group
$\Gamma$.
\end{proof}

\section{Reduction to a compact parameter set}\label{conclusion}
Here the variables $x,y,z$ are simply complex numbers. Construct
$t=xe_1+ye_2+ze_3$ and $W_i=te_{i+1}$ as above, and let
$S=( (\im x)^2+(\im y)^2+(\im z)^2 )^{1/2}$. For each product $q$,
$m(q)$ is the Euclidean norm of the imaginary parts of its four
quaternion coordinates. No discreteness assumption is made.

\begin{lem}[Vertex coordinates, computer-assisted]\label{a2}
There are no $x,y,z\in\CC$ satisfying $x^2+y^2+z^2=1$, \eqref{range},
$S=m(t)\le0.396$ and all of the following requirements.
\begin{enumerate}
\item Each number in \eqref{early} has modulus at least $0.202$ and satisfies \eqref{gap} for $1\le n\le7$.
\item In each of the three pairs of Lemma~\ref{exception}, at least one entry has modulus at least $0.202$.
\item For every product of one to eleven letters from $\{W_0,W_1,W_2\}$, the two conditions of Lemma~\ref{trace} hold for $1\le n\le7$. Whenever $S\ge0.36$, $m(q)<1/\sqrt3$ and all four coordinates are nonzero, at least one pair satisfies \eqref{pairs}.
\end{enumerate}
\end{lem}
In condition~(3) the displacement and trace inequalities are the
conclusions of Lemma~\ref{trace}, with their stated nonvanishing
hypotheses. The sign choice for $z$ does not affect the assertion. Conjugation by
$e_3$ and negation of the lift of $t$ change only that sign, taking each word to a
conjugate up to sign and changing coordinate signs. The tests are invariant under
these changes. Only the enclosing parameter box needs to be compact. Strict
nonvanishing conditions inside the tests are checked individually.

\begin{proof}[Proof of Lemma~\ref{a2}]
We give the reduction to four real variables here. Appendix~\ref{app2}
proves the exclusion tests and reports the exhaustive calculation.
Order the four variables as $\re x,\im x,\re y,\im y$.
By \eqref{range} and $|x|^2+|y|^2+|z|^2=1+2S^2$ they lie in
$[0,1]^3\times[-1/2,1/2]$. On a closed box in these variables we
enclose $1-x^2-y^2$. If a sign of its square root can be enclosed
by the residual test \eqref{sqrt}, it suffices to work with that
enclosure by the preceding sign symmetry.

There are two ways to exclude a box. First, a bound for the
parameters or for one of the expressions in (1) or (2) can fail on
the whole box. Second, one word of length at most eleven can violate
(3) throughout the box. In the second case we certify the required
nonzero coordinates before using any inequality with that hypothesis.
In particular, to contradict the last clause of (3) we must rule out
all six pairs for the same word. The computation need not evaluate
every word. Failure to find a witness leads to subdivision.

The integer tests in Appendix~\ref{app2} are sufficient conditions
for the corresponding exclusions. Every box not excluded is bisected
in all four coordinates. Inductively, any solution belongs to a
retained box at each depth. The traversal in Appendix~\ref{app2}
has zero retained boxes at depth \FinalDepth. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
\emph{Part (1).} For a noncompact link orbifold \cite[Lemma~2.2]{AF} gives $V\ge\vt/2>\vv$. For a
closed manifold the minimum-volume theorem \cite{GMM,Milley} gives $V\ge\vw$.
Suppose now that the orbifold is closed, reduced, singular and $V\le\vv$. In the
presence of a label three, Proposition~\ref{threedone} gives the
conclusion. Suppose all labels are two. Theorem~\ref{top}(2) gives
a single knot because $\vv<b/2$. Propositions~\ref{shortpair}
and~\ref{dumbbell} and Lemmas~\ref{packing} and~\ref{finiteH} give the vertex group
and the half-turn used in Section~\ref{quat}. Equations~\eqref{range}
and~\eqref{origin} give the normalization with $S<0.396$ in the chosen
frame. The quantities in \eqref{early} are nonzero half-traces
of loxodromics, so Lemma~\ref{trace} gives condition~(1) of
Lemma~\ref{a2}. Lemma~\ref{exception} gives (2). Every product in
(3) is a word in $t$ and the vertex stabilizer, so Lemma~\ref{trace}
applies. When the additional hypotheses of the pair test hold,
Lemma~\ref{pair} supplies the required pair. In particular we have
not assumed any global lower bound on $S$. This proves (3) and
contradicts Lemma~\ref{a2}.

\emph{Part (2).} Let $\OO$ be any link orbifold with $V\le\vs$. The preceding
bounds again exclude cusps and manifolds. Replace every order greater than three by
three. The nonhyperbolic alternatives of \cite[Proposition~2.5]{AF} have original
volume at least $0.1658$ or $0.2537$. In the hyperbolic alternative the reduced
volume is at most $V$, with strict decrease if any label changes. By the reduced
classification this volume is $\vs$, forcing equality and no label change.
Conversely $\OO_L$ has the required volume. This last argument does not assert a gap
above $\vs$ for arbitrary unreduced labels.
\end{proof}

\section{Bounds from essential surfaces}\label{guts}
The role of torsion in Section~\ref{arith} was to control a covering
degree. There is a related divisibility argument for Euler characteristic
after cutting along a surface. Here the relevant orders can be read off
a single complementary component. We first recall how this occurs for
a sphere meeting the singular locus in four points. This section uses
neither Lemma~\ref{a3} nor Lemma~\ref{a2}.

\subsection{The four-cone-point sphere}
Atkinson, Mallepalle, Melby, Rafalski and Vaccaro \cite[Theorem~1.1]{AMMRV} study a
compact, orientable, irreducible, turnover-reduced orbifold with underlying space
$S^3$, hyperbolic interior of finite volume, and an incompressible suborbifold
$F=S^2(n_1,n_2,n_3,n_4)$. Put
\[
 E=2-\sum_{i=1}^4n_i^{-1},\qquad E_{ab}=1-n_a^{-1}-n_b^{-1}.
\]
A full side contributes $\vo E/2$ to their lower bound. A partially contributing
side gives $\vo E_{ab}/2$ for the two orders retained in the relevant piece, whose
other two cone points have order two. Their cases combine the two sides and describe
the remaining empty-guts configurations by $I$-bundles and tangle gluings. Here
\emph{guts} refers to the part of the cut orbifold remaining
after its characteristic pieces have been removed. Each positive contribution is at
least $\vo/12$. Indeed each order is at least two, and increasing any order from two
to at least three decreases its reciprocal by at least $1/6$.

The hypothesis on $F$ is essential. When all four orders equal two, $F$ has a torus
double cover. An injection of its orbifold fundamental group into a cocompact
Kleinian group would give a subgroup $\ZZ^2$, impossible since an abelian subgroup
containing a loxodromic preserves its axis and is virtually cyclic. Thus in the
closed all-two case a transverse four-point sphere cannot supply the required
incompressible suborbifold. The argument of Sections~\ref{small}--\ref{conclusion}
avoids this hypothesis.

\subsection{Local divisibility and singular arcs}
Let $\mathcal M$ be a closed orientable hyperbolic $3$-orbifold with arbitrary
underlying manifold. Take a nonempty essential two-sided orientable $2$-suborbifold
$R$ arising from a closed embedded surface transverse to the singular locus. We use
essentiality and characteristic suborbifolds in the sense of
Futer and Shalen \cite[Sections~4.17 and~10]{FS}. In the present closed setting
each component of $R$ is required to be $\pi_1$-injective in the
orbifold sense and to bound no discal $3$-suborbifold. A discal
$3$-orbifold is the quotient of a ball by a finite orthogonal group. Their volume estimate extends the manifold
inequality of Agol, Storm and Thurston \cite{AST} to this setting. For each
component $N$ after cutting along $R$ choose a characteristic suborbifold $C_N$. Let
$G$ range over the components of the closure of the complement of $C_N$, with angles
straightened as in \cite[Section~10]{FS}. Denote the collection with $\chi_{\rm
orb}(G)<0$ by $\mathcal G_-$. Count components separately even when they lie on the
same side of $R$.

\begin{prop}\label{local}
Let $e_G$ be the least common multiple of the orders of the local groups in $G$,
taking the empty least common multiple to be one. Then
\begin{equation}\label{localbound}
 \vol\mathcal M\ \ge\ \vo\sum_{G\in\mathcal G_-}\frac{1}{e_G}.
\end{equation}
For a link orbifold one can replace $e_G$ by the least common multiple $a_G$ of the
labels of the singular arcs of $G$, omitting singular circles.
\end{prop}
\begin{proof}
By \cite[Proposition~10.11(3) and Theorem~10.16]{FS}, each component has nonpositive
Euler characteristic and
\[
 \vol\mathcal M\ge\vo\sum_N -\chi_{\rm orb}(\ol{N\setminus C_N})
   =\vo\sum_{G\in\mathcal G_-}-\chi_{\rm orb}(G).
\]
The bar denotes closure before straightening. For a triangulation respecting all
strata the orbifold Euler characteristic is the alternating sum of simplex weights
$1/|\operatorname{Stab}(\sigma^\circ)|$. Multiplying by $e_G$ gives an integer. If
negative, this integer is at most $-1$. In the link case the singular locus in a
straightened piece consists of arcs and circles. An arc of order $n$ changes the
weight sum by $-(1-1/n)\chi([0,1])$, and the corresponding change for a circle is
zero. Hence
\begin{equation}\label{arcchi}
 \chi_{\rm orb}(G)=\chi(|G|)-\sum_{\text{singular arcs }I\subset G}(1-1/n_I).
\end{equation}
Multiplication by $a_G$ suffices in this case.
\end{proof}

\begin{cor}\label{localized}
Write $k=|\mathcal G_-|$. In an all-two link orbifold, $\vol\mathcal M\ge k\vo/2$.
In a link orbifold with labels two and three, $\vol\mathcal M\ge k\vo/6$. For an
orbifold whose singular graph has all edges of order two and vertex groups $V_4$,
$\vol\mathcal M\ge k\vo/4$.
\end{cor}
\begin{proof}
The respective local orders divide two, six and four. Apply Proposition~\ref{local}.
\end{proof}

Suppose now that $\mathcal M$ is a link orbifold and each sphere component of
$|\partial G|$ has at least four cone points for $G\in\mathcal G_-$. This last
condition holds in the no-essential-turnover setting of \cite[proof of
Proposition~11.1, assertions 11.1.1--11.1.2]{FS}. It may also be checked directly on
the straightened boundary. For $W$ a boundary component let $g_W$ be its genus and
$k_W$ the number of cone points.

\begin{prop}[Multiplicity bound]\label{multiplicity}
Under these hypotheses,
\[
 \vol\mathcal M\ge
 \vo\sum_{G\in\mathcal G_-}
 \max\left\{\frac1{a_G},\ \sum_{I\subset G}
                    \left(\frac12-\frac1{n_I}\right)\right\},
\]
where the inner sum is over singular arcs. If every such arc has order at least
$m\ge3$, then $\vol\mathcal M\ge k\vo(1-2/m)$.
\end{prop}
\begin{proof}
By doubling the underlying orientable $3$-manifold, $2\chi(|G|)=\chi(|\partial G|)$.
Each arc has two endpoints, so \eqref{arcchi} gives the exact identity
\[
 -\chi_{\rm orb}(G)=
 \frac12\sum_{W\subset\partial G}\big(2g_W-2+k_W/2\big)
       +\sum_{I\subset G}(1/2-1/n_I).
\]
All terms in the first sum are nonnegative by the sphere hypothesis. This and the
divisibility in Proposition~\ref{local}, applied component by component, give the
maximum. If a piece has at least two arcs, the second sum is at least $1-2/m$. With
just one arc there are only two endpoints, so there is no sphere component. The
first sum including its factor $1/2$ is at least $1/2$ and the total is at least
$1-1/m$. With no arcs, negativity and integrality give at least one. Summing proves
the second bound.
\end{proof}
If $\mathcal G_-$ is empty, the volume inequality gives no positive
lower bound, but the cut pieces have restricted topology. An
\emph{orbifold book of $I$-bundles} has pages that are orbifold
$I$-bundles, attached along their vertical boundaries to bindings, in
the precise sense of \cite[Section~7.4]{FS}.

\begin{cor}\label{book}
Suppose that $\mathcal M$ is a closed orientable hyperbolic link orbifold with all
labels two and $\vol\mathcal M<\vo/2$. For every $R$ as above, each component after
cutting along $R$ is an orbifold book of $I$-bundles. The same conclusion holds for
a closed orientable hyperbolic $3$-orbifold whose singular graph has all edges of
order two and vertex groups $V_4$ at volume below $\vo/4$.
\end{cor}
\begin{proof}
Corollary~\ref{localized} forces $k=0$. Each component of each characteristic
complement has nonpositive Euler characteristic, so $\chi_{\rm orb}(\ol{N\setminus
C_N})=0$ for every $N$. Simplicity follows from \cite[Theorem~10.16]{FS} and the
book conclusion from \cite[Proposition~10.12]{FS}.
\end{proof}

The general link bound per non-book piece in the absence of essential turnovers
already appears in \cite[Proposition~11.1]{FS}. The point of \eqref{arcchi} and
Proposition~\ref{multiplicity} is to retain the orders actually occurring on each
component. Neither argument classifies the empty-guts configurations for general
underlying spaces.

\appendix
\section{Verification of the axis comparisons}\label{app3}
We give the verification for Lemma~\ref{a3}. For each part
of the parameter region we either exclude it by strict bounds or
prove one of the three polynomial equations. We write $\mathcal D(a,r)$ for the closed disk with center
$a$ and radius $r$, abbreviated $(a,r)$ in interval calculations. The words used to find these failures need not generate the relations of the lattice.

\subsection{Rational bounds and disk arithmetic}
For the elementary scalar estimates in the paper it suffices to use the following
enclosures, increasing the number of terms for closer comparisons. For $0\le u\le2$
put $E_{16}(u)=\sum_{j=0}^{16}u^j/j!$. The successive ratios in the remaining tail
are at most $2/18$, so
\[
 E_{16}(u)\le e^u\le E_{16}(u)+2u^{17}/17!.
\]
For $\operatorname{artanh} v$, $0<v<1$, the tail starting at $v^{2r+1}/(2r+1)$ is
bounded by this term divided by $1-v^2$. This gives
$\log3=2\operatorname{artanh}(1/2)$. The bounds $3.14159<\pi<3.14160$ follow, for
instance, by the alternating arctangent series in
$\pi/4=4\arctan(1/5)-\arctan(1/239)$ through degree eleven with first omitted term
bounds. For the ideal volumes we use Milnor's formulas \cite[Chapter~7]{Thu},
$\vt=3\mathcal L(\pi/3)$ and $\vo=8\mathcal L(\pi/4)$, where $\mathcal L$ is the
Lobachevsky function. For clarity, the product for $\sin t/t$ gives
\[
 \mathcal L(t)=-\int_0^t\log(2\sin u)\dd u
 =t(1-\log(2t))+\sum_{j\ge1}
 \frac{\zeta(2j)t^{2j+1}}{j(2j+1)\pi^{2j}}\qquad (0<t<\pi).
\]
This follows by expanding $-\log(1-u^2/(n\pi)^2)$ in each factor and integrating the
nonnegative terms. Keep $t^3/18+t^5/900+t^7/19845+t^9/340200$ from the sum. At
$t=\pi/3$ and $\pi/4$ use $3.14159$ for $\pi$ in these positive powers and $3.14160$
in the decreasing function $t(1-\log(2t))$. With
$\log(2t)=2\operatorname{artanh}((2t-1)/(2t+1))$ and $r=12$ in the tail bound this
gives $\vt>1.0149$ and $\vo>3.6638$.

Multiplication and inversion before rounding use
\[
 (a,r)(b,t)\subseteq(ab,|a|t+|b|r+rt),\qquad
 (a,r)^{-1}\subseteq\left(a^{-1},\frac{r}{|a|(|a|-r)}\right)
\]
for $|a|>r$ in the second formula. These follow by expansion and the reverse
triangle inequality. Centers and radii are stored as integers in units $1/D$. A
rounded center product has error below $\sqrt2/D$. For a radius obtained by one
final downward integer division, adding $3/D$ covers both errors. Lengths use the
integer square root of the sum of two squares. Its floor is a lower bound and the
floor plus one unit is an upper bound. In the wide calculation the estimate
\[
 \sqrt{a^2+b^2}\le\max(|a|,|b|)+(5/12)\min(|a|,|b|)
\]
follows by convexity of $\sqrt{1+t^2}$ between $0$ and $1$. All square root guesses
in that calculation are corrected by testing integer squares on both sides.

The function $H$ is $1$-Lipschitz by the triangle inequality. If $h_2(a)$ is the sum
of the two rounded-down lengths from $a$ to $\pm1$, then the range of $2H$ on
$(a,r)$ lies in
$[h_2(a)-2r,h_2(a)+2r+2/D]$. A square of half-side $h$ is enclosed by the disk of its center with radius $\sqrt2h$ rounded up. A distinctness test succeeds only if the entire relevant disk avoids the forbidden value, or if a nonzero transverse coefficient is certified as allowed in Section~\ref{three}.

\subsection{The narrow interval}
The program \pkg{order3/axis_narrow.py} uses $D=10^8\,2^{66}$.
The initial square $[0,2]^2$ contains all possible values of $s$,
since $|s|\le H(s)$. Discard a square only if its enclosure
misses $1.077\le H(s)\le1.225$, a strict comparison succeeds, or
the whole square has been assigned to one of the nine disks below.
Every unassigned square on which the tests fail is divided into
four congruent closed squares.

The list \pkg{words} specifies a subset of the sign strings in
\eqref{rot}. Compute the polynomials $u,z,y$ for each string,
starting at $(x,y,z)=(0,1,0)$. The degree of $u=x+sy$ is at most
fourteen. To evaluate them on a square with center $s_0$, shift
the polynomials by a nearest point $a$ of $(\ZZ+i\ZZ)/8$ and apply
Horner's rule to $s-a$. All coefficients after the shift are exact
in units $1/D$, since $4^{13}8^{14}=2^{68}$ divides $D$. The
implementation also checks divisibility at each shift. In Horner's
rule the upper bound for $|s-a|$ includes the radius of the square's
enclosing disk. At every step the radius includes the rounding
allowance from the preceding subsection.

Let $h_-$ be a lower bound for $H(s)$ on the square. For the
comparison of $U$ with $A$, the upper bound for $H(u)$ must be
strictly less than $h_-$. In addition, the disk for $u$ must miss
both $1$ and $-1$, or one of the disks for $y,z$ must miss zero.
The latter test is valid even at $u=\pm1$ by linear independence
of the three basis vectors. The first stage terminates at depth
at most nineteen with $6\,865$ leaves. Of these, $60$ have been
assigned to the following disks, all of radius $10^{-5}$.
The column marked $N$ counts the assigned leaves.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Center & $N$ & Lower bound for $H(s)$ & Upper bound for $|w|$ & Leaves in $w$\\
\midrule
$0.1870350+0.6096491i$&12&1.175&4.77&330\\
$0.7675919+0.5058300i$&8&1.197&4.01&309\\
$0.1377170+0.6676275i$&4&1.204&3.82&312\\
$0.5585190+0.5998548i$&8&1.207&3.75&363\\
$0.3333333+0.6666667i$&5&1.216&3.55&492\\
$0.4714045+0.6522122i$&8&1.224&3.39&330\\
\bottomrule
\end{tabular}
\end{center}

On each of these six disks, the lower bound for $H(s)$ follows
from the center value and the radius. The upper bound for $|w|$
uses the exponent in Lemma~\ref{a3}, with $\pi>3.14159$ and the
exponential estimate above. The program checks both bounds with
rational arithmetic. Cover $[0,8]\times[-12,12]$ by three squares
of side eight in the $w$-plane. Exclude squares incompatible with
the indicated upper bound or with
\[
 |w|\ge1,\qquad \re w\ge1/2,\qquad (\im w)^2\le3(\re w)^2.
\]
On the remaining squares use \eqref{screw} with $m=1$. In the
first row use words of length at most four and $j=-1,0,1$. In the
other five rows the words in \pkg{selection} with $j=0$ suffice.
The two coefficients of $w,w^{-1}$ include reciprocal powers of
$\exp(2\pi i/3)$, respectively. An inversion is attempted only if
the enclosing disk misses zero. Except for the empty word, require
the disks for $u-s$ and $u+s$ both to miss zero. An upper bound for
$H(U\cdot P(B))$ strictly below the tabulated lower bound for $H(s)$
then excludes the product of the whole $s$ disk with that $w$
square. Otherwise subdivide the square. The last column gives the
terminal counts. No unresolved square remains at depth seven.

\begin{center}\small
\begin{tabular}{@{}lrccl@{}}
\toprule
Center & $N$ & Word & $i$ & $Q_i(s)$\\
\midrule
$0.2516259+0.4965745i$&9&\texttt{++--++}&1&$(5-9s^2)/32$\\
$0.4885237+0.5283680i$&5&\texttt{++---++}&2&$-3(27s^3+9s^2-27s-1)/64$\\
$1.1646531$&1&\texttt{++++++}&3&$-3(s-1)(3s+1)/32$\\
\bottomrule
\end{tabular}
\end{center}

For each of the last three disks the word is read from left to
right in \eqref{rot}. Its transverse coefficient satisfies
$z=F_i(s)Q_i(s)$, checked by equality of coefficients.
The routine \pkg{check_special} applies disk arithmetic to the
whole disk and checks
\[
       H(u)<1.06,\qquad 1.10<H(s)<1.17,\qquad 0\notin Q_i(\mathcal D).
\]
Here $\mathcal D$ denotes the disk in the given row. Thus the
absence of a valid strict improvement forces $z=0$, whence
$F_i(s)=0$. The first two disks lie strictly in the upper
half-plane. The last disk gives no additional root of $F_1$ or
$F_2$, since $F_3$ has no common root with either polynomial
by the Euclidean algorithm. This accounts for all $60$ assigned
leaves and proves the claimed alternatives in the narrow interval.

\subsection{The wide interval}
The program \pkg{order3/axis_wide.cpp} covers
$1.225\le H(s)\le1.62$. Use the same initial square for $s$ and
the three squares of side four forming $[0,4]\times[-6,6]$ for $w$,
since $\exp(0.274/0.225)<4$. On an $s$ disk $(a,r)$ meeting the
range of interest, the program uses the lower bound
\[
  l=\max\{h_2(a)-2r,\ \lfloor 2.45D\rfloor/D\}\le 2H(s).
\]
To bound $|w|$ from above, round $0.548/(l-2)$ upwards, rounding
the numerator up first. For this exponent $t<2$, sum the series
for $e^t$ through degree twelve with upward rounding. Each term
after the twelfth is at most $2/13$ times the preceding one.
Adding twice the twelfth term therefore more than covers the tail.

The list \pkg{letters} contains the empty string and selected sign
strings of length at most three. For each $s$ square of half-side at
most $1/16$, \pkg{Ax::prep} tries the rotation comparison against
$A$ and prepares the three coefficients in \eqref{screw}, applying
the distinctness tests of Section~\ref{three}. A comparison with $A$
can remove the entire square independently of $w$. For each
remaining product of squares, test the modulus and sector of $w$
as in the narrow interval. When the $w$ disk misses zero and the
half-side is at most $1/2$, try \eqref{screw} with both signs of
$m$, $1\le|m|\le2$, and $j=-1,0,1$. For half-side at most $1/16$
also try the composed motions. In this last test the dot product
disk must avoid both $1$ and $-1$. Every successful comparison
uses an upper bound for twice the new $H$ strictly smaller than $l$.

At depth $d_s$ in $s$ the target depth in $w$ is
$\max(2,d_s-2)$. Split an unresolved $w$ square into four until
it reaches this depth. Pass all surviving $w$ squares to each
of the four children in $s$. For the initial larger $s$ squares
the $w$ list is passed on unchanged. Thus by induction the union of
the remaining products covers every still possible parameter pair.
A surviving box at depth $21$ in $s$ is a failure.

With $D=2^{34}$ the calculation visits $107\,301$ squares for $s$ and makes
$7\,355\,908$ tests of $w$ squares. Repeating with $D=2^{37}$ and $\max(2,d_s-3)$
gives $244\,617$ and $10\,592\,758$, respectively. Both computations terminate with
no unresolved pair. This is a repeated calculation on a different grid using the
same comparison formulas.

\section{Verification of the vertex inequalities}\label{app2}
We give the verification for Lemma~\ref{a2}. The program \pkg{vertex.cpp} proposes a word and the integer routines in \pkg{integer.hpp} decide whether a box can be removed. A proposed word may be absent when the direct tests alone suffice. Every removal, including one based on a cached word, must pass the integer routine \pkg{cert::erase} on the current box.

\subsection{The root box and square roots}
Since $S\le0.396$, \eqref{range} and the norm identity imply
\[
 |x|\le\sqrt{1.32/3}<0.68,\qquad
 |y|\le\sqrt{1.32/2}<0.82,\qquad |z|^2\ge1/3 .
\]
The last bound follows from $|x|^2+|y|^2+|z|^2\ge1$. All imaginary parts have
modulus less than $0.4$. Use coordinates $(\re x,\im x,\re y,\im y)$, center
$(1/2,1/2,1/2,0)$ and half-side $1/2$. Bisect all four directions whenever the
current box is not excluded. The resulting centers and half-sides through depth
fifteen are exact dyadic numbers representable in units $1/D$, $D=2^{36}$.

For a box of half-side $h$, use radii $f\ge\sqrt2 h$ rounded up for the two complex
coordinates. Disk arithmetic gives $z^2=1-x^2-y^2\in(u,r)$. The identities
$|z|^2=|z^2|$ and $(\im z)^2=(|z^2|-\re z^2)/2$ give preliminary bounds even before
taking a root. For a proposed dyadic center $z_c$, compute an upper bound $\eta\ge
r+|z_c^2-u|$, including the center truncation. If $|z_c|^2>\eta$, then one choice of
root satisfies
\begin{equation}\label{sqrt}
 |z-z_c|\le r_z=\frac{\eta}{|z_c|+\sqrt{|z_c|^2-\eta}} .
\end{equation}
Indeed the segment from $z_c^2$ to $z^2$ lies in a disk missing zero. Continue the
square root starting at $z_c$ and integrate its derivative along that segment. The
integral is bounded by $\int_0^1\eta/(2\sqrt{|z_c|^2-t\eta})\dd t$, equal to the
displayed expression. Either sign suffices by the sign invariance following
Lemma~\ref{a2}. The denominator is rounded down and the quotient up. When the
estimate is unavailable the box is subdivided unless already excluded. The sign and
precision of the initial root guess play no role after the residual test.

\subsection{Products and trace tests}
For the disk product $(a,r)(b,t)$ the vertex code rounds
$|a|t$ and $r(|b|+t)$ separately upwards, using upper bounds for
the center moduli. It then adds $2/D$ for truncation of the new
center. This accounts for the difference from the $3/D$ allowance
in Appendix~\ref{app3}, where a radius is rounded down.
Use these disk bounds for \eqref{early} and the three pairs in
Lemma~\ref{exception}.
The code stores
$\lfloor 0.202D\rfloor$ and $\lfloor 0.172125D\rfloor$
for the two lower thresholds and $\lceil0.396D\rceil$ for the upper
threshold. This weakens each exclusion in the safe direction.
For the exceptional pairs the tests compare upper bounds for both moduli with the downward-rounded
$0.202$. For $A_0$ one may compare its doubled numerator with twice this threshold.
No decision that a small coordinate is nonzero is implicit here.

For longer words let $q_*,v_*$ be a true product and next generator, $q,v$ their
centers, and $\norm{q_*-q}_2\le r_q$, $\norm{v_*-v}_2\le\epsilon$ with
$\epsilon\ge\sqrt{2f^2+r_z^2}$. The quaternion norm is the Frobenius norm of its
matrix divided by $\sqrt2$. For a real quaternion the matrix operator norm equals
the Euclidean norm. Thus the operator norm at the center $q$ is at most $\norm{\re
q}_2+\norm{\im q}_2$. For a determinant-one generator $v_*$ it is at most
$\sqrt{1+S_+^2}+S_+$, since $\norm{\re v_*}_2^2=1+m(v_*)^2$ and $m(v_*)=S\le S_+$.
The identity
\[
 q_*v_*-qv=(q_*-q)v_*+q(v_*-v)
\]
gives the upward-rounded update
\[
 r_{\rm new}=(\sqrt{1+S_+^2}+S_+)r_q+
 \epsilon(\norm{\re q}_2+\norm{\im q}_2)+16/D .
\]
Each truncated complex product has error less than $2/D$. Each of four coordinates
is a sum of four such products, so the joint error is at most $16/D$. The initial
radius is $\epsilon$. In the search, words are multiplied on the right. Reversing
the digit string gives the left multiplication convention of Section~\ref{fields}.
Both ranges include precisely the same products when all words of the given lengths
are allowed.

A coordinate of the computed center is certified nonzero only if its modulus exceeds
$r_q$. For a general half-trace test on a product, two nonzero coordinates and
exclusion of zero for the tested coordinate are required. The special values in
\eqref{early} are known separately. For $n=1,2$ use $b^2-1$ and $4b^2(b^2-1)$. For
$3\le n\le7$ use
\[
 T_n(b)^2-1=(b^2-1)U_{n-1}(b)^2,\qquad
 U_{n-1}(b)=\prod_{j=1}^{n-1}2\big(b-\cos(j\pi/n)\big).
\]
The polynomials of the second kind satisfy $U_0=1,U_1=2b$ and
$U_{j+1}=2bU_j-U_{j-1}$. At initialization the program checks opposite strict signs
by this recurrence at both endpoints of each interval of radius $128/D$ around a
proposed root. The intervals are disjoint and their number equals the degree, so
they enclose every root. If the center of the $j$th root interval is $c_j$, a disk
of center $a$ and radius $r$ for $b$ gives the bound
\[
 |T_n(b)^2-1|
 \le \sup |b^2-1|\,
     \left(\prod_{j=1}^{n-1}2(|a-c_j|+r+128/D)\right)^2 ,
\]
where the supremum is over the disk and is bounded by disk arithmetic. Taking absolute values of the real and imaginary center
coordinates is harmless since conjugation and negation preserve these modulus tests.

\subsection{Displacements, pairs and counting}
Let $S_-$ be a lower bound obtained by summing the squares of lower bounds for the
absolute imaginary parts of $x,y,z$ and taking the square root downwards. Let
$p\ge\norm{\im q}_2+r_q$ with $q$ the word center. Three certified nonzero
coordinates and $p<S_-$ suffice for exclusion. The pair test is applied only for
four certified nonzero coordinates, $S_-\ge0.36$ and $3p^2<1$. Use
$D_+=2(p^2-S_-^2)$ rounded up, after the preceding displacement test. For a pair of
center coordinates $u,v$, put $a=\sqrt{|u|^2+|v|^2}$. The true $B$ lies between
\[
 \max(0.202,|u|-r_q)^2+\max(0.202,|v|-r_q)^2
 \quad\text{and}\quad (a+r_q)^2 ,
\]
with $0.202$ rounded down for the lower bound. For perturbations $\Delta u,\Delta v$
the linear error of $2\im(u\ol v)$ is at most $2ar_q$ by Cauchy--Schwarz. The
remaining error is at most $2|\Delta u\,\Delta v|\le r_q^2$. Hence $J$ differs from
its center value by at most $2ar_q+r_q^2$. Use these bounds to check failure of at
least one inequality in \eqref{pairs} for each of the six pairs. A single unexcluded
pair prevents deletion by this test. More explicitly, with subscripts
$-$ and $+$ denoting lower and upper bounds, respectively, the
integer comparisons for a given pair are
\[
  294 B_->1000D_+,\qquad 1000J_+<708B_-,\qquad
  J_-^2>2D_+ B_+ .
\]
At least one must hold for each pair. The choice may vary with the
pair. No such test is used on a box for which $S_-<0.36$.

\subsection{Coverage of the parameter box}
The recursion is as follows. The integer inputs
to the test are the four center coordinates and the half-side, all
in units $1/D$. The root center in these units is
$(D/2,D/2,D/2,0)$ and its half-side is $D/2$.
For a box $(c,h)$ the search routine may propose a direct test
or a word. A proposed word is encoded in base four by the digits
$1,2,3$ for the letters $W_0,W_1,W_2$. The code zero requests only
the direct tests. A nonzero code must be less than $4^{11}$ and
have no zero digit. The following recursion starts at depth zero.
\begin{enumerate}
\item If an exclusion is proposed, recompute it with \pkg{cert::erase}
on $(c,h)$. Stop on this box only if the integer test succeeds.
\item Otherwise retain the box. If the depth is fifteen, report
failure. At smaller depth, check that $h$ is even and visit
\[
            \big(c+(h/2)\epsilon,h/2\big)
            \quad\text{for every }\epsilon\in\{-1,1\}^4.
\]
\end{enumerate}
At depth seven the boxes are stored as jobs and assigned to worker
threads. Each job continues the same recursion. All subdivision
coordinates are integers. The sixteen children cover their parent,
including its boundary. The floating-point search receives copies
of the coordinates. It can decline to propose a test, in which case
the box is retained.

\begin{center}\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
Depth & Visited & Retained & Depth & Visited & Retained\\
\midrule
0&1&1&7&3\,312\,560&1\,793\,249\\
1&16&8&8&28\,691\,984&13\,340\,228\\
2&128&92&9&213\,443\,648&21\,052\,458\\
3&1\,472&725&10&336\,839\,328&374\,692\\
4&11\,600&3\,996&11&5\,995\,072&1\,955\\
5&63\,936&27\,993&12&31\,280&632\\
6&447\,888&207\,035&13&10\,112&0\\
\bottomrule
\end{tabular}
\end{center}
Write $N_i$ and $R_i$ for the two counts at depth $i$. The
reference run visited $\NodeTotal$ boxes, with no retained box at
depth \FinalDepth. Subsequent levels have zero counts. The program checks
$N_0=1$, $N_{i+1}=16R_i$ and the number of scheduled jobs. It also
checks the subdivision identity
\[
       \sum_{i=0}^{15}(N_i-R_i)\,16^{15-i}+R_{15}=16^{15}.
\]
This identity counts the finest boxes represented by the terminal
nodes. The geometric coverage follows from the child rule, and the
identity provides a check on its execution. In the run record the
last column counts rejected proposals. Such rejections never
eliminate a box.

\subsection{Reproducing the computations}
To repeat both searches, open the \pkg{anc/} directory in the
source archive and run the following command with Python assertions
enabled.
\begin{center}
\pkg{python3 verify.py full}
\end{center}
\noindent The driver checks the file digests and elementary estimates,
tests the symbolic identities and runs both searches. It requires
SymPy \cite{Sympy} and a GNU C++17 compiler with OpenMP, signed
128-bit integers and sanitizer support. The shorter command
\mbox{\pkg{python3 verify.py quick}} checks only the digests, recorded
level counts and elementary estimates.

To inspect the programs without running the searches, use
\begin{center}
\pkg{python3 verify.py extract checks}
\end{center}
\noindent This creates a new directory \pkg{checks} containing
\pkg{README.md} and the files named in Appendices~A and~B.
The Python programs are in \pkg{py/}, the C++ sources are plain
text in \pkg{cpp_sources.py}, and the reference data are in
\pkg{records.json}. A full run restores these files in a temporary directory.

\subsection*{Scope of the computation}
The computations prove the two finite lemmas by covering closed
parameter boxes. Python integer arithmetic is arbitrary precision.
The C++ tests use fixed-point integers, wider intermediate products,
range checks and builds with overflow detection. A failed check or
an unresolved terminal box invalidates the run. The branching heuristics
can affect the counts, but a proposed deletion is accepted only by
the stated interval inequalities. The counts and checksums help
detect changes in the computation. The geometric reductions are
proved in the text.

\section*{Disclosure of AI assistance}
The author selected the problem and directed the investigation and
revisions. OpenAI's ChatGPT and Codex generated most of the text and
contributed substantially to developing the mathematical arguments,
deriving estimates, writing and running the verification programs,
and checking references. Repeated runs share code and mathematical
formulas. The proposed proof has not been independently verified in
full. The author is responsible for the claims, citations and code.


\begin{thebibliography}{AMMRV}
\setlength{\itemsep}{.5pt plus .5pt}

\bibitem[Ag1]{AgT}
I.~Agol, \emph{Tameness of hyperbolic $3$-manifolds}, preprint (2004), \href{https://arxiv.org/abs/math/0405568}{arXiv:math/0405568}.

\bibitem[Ag2]{Ag}
I.~Agol, \emph{The minimal volume orientable hyperbolic $2$-cusped $3$-manifolds},
Proc. Amer. Math. Soc. \textbf{138} (2010), 3723--3732.

\bibitem[ACS]{ACS}
I.~Agol, M.~Culler and P.~B.~Shalen, \emph{Dehn surgery, homology and hyperbolic
volume}, Algebr. Geom. Topol. \textbf{6} (2006), 2297--2312.

\bibitem[AST]{AST}
I.~Agol, P.~A.~Storm and W.~P.~Thurston, \emph{Lower bounds on volumes of hyperbolic
Haken $3$-manifolds}, with an appendix by N.~Dunfield, J. Amer. Math. Soc.
\textbf{20} (2007), 1053--1077.

\bibitem[Al]{Alp}
R.~C.~Alperin, \emph{An elementary account of Selberg's lemma}, Enseign. Math. (2)
\textbf{33} (1987), 269--273.

\bibitem[ACCS]{ACCS}
J.~W.~Anderson, R.~D.~Canary, M.~Culler and P.~B.~Shalen, \emph{Free Kleinian groups
and volumes of hyperbolic $3$-manifolds}, J. Differential Geom. \textbf{43} (1996),
738--782.

\bibitem[Arm]{Arm}
M.~A.~Armstrong, \emph{The fundamental group of the orbit space of a discontinuous
group}, Proc. Cambridge Philos. Soc. \textbf{64} (1968), 299--301.

\bibitem[AFW]{AFW}
M.~Aschenbrenner, S.~Friedl and H.~Wilton, \emph{3-Manifold Groups}, EMS Series of Lectures in Mathematics, European Mathematical Society, 2015. See also \href{https://arxiv.org/abs/1205.0202}{arXiv:1205.0202}.

\bibitem[AF]{AF}
C.~K.~Atkinson and D.~Futer, \emph{Small volume link orbifolds}, Math. Res. Lett. \textbf{20} (2013), 995--1016. \href{https://arxiv.org/abs/1211.5057}{arXiv:1211.5057}.

\bibitem[AMMRV]{AMMRV}
C.~K.~Atkinson, J.~Mallepalle, J.~Melby, S.~Rafalski and J.~Vaccaro, \emph{Guts and volume for hyperbolic $3$-orbifolds with underlying space $S^3$}, Topology Appl. \textbf{243} (2018), 100--113. \href{https://doi.org/10.1016/j.topol.2018.05.004}{doi:10.1016/j.topol.2018.05.004}.

\bibitem[Bo]{Borel}
A.~Borel, \emph{Commensurability classes and volumes of hyperbolic $3$-manifolds},
Ann. Scuola Norm. Sup. Pisa Cl. Sci. (4) \textbf{8} (1981), 1--33.

\bibitem[Bor]{Bor}
K.~B\"or\"oczky, \emph{Packing of spheres in spaces of constant curvature}, Acta
Math. Acad. Sci. Hungar. \textbf{32} (1978), 243--261.

\bibitem[Br]{Bredon}
G.~E.~Bredon, \emph{Introduction to Compact Transformation Groups}, Pure and Applied
Mathematics \textbf{46}, Academic Press, 1972.

\bibitem[BH]{BH}
M.~R.~Bridson and A.~Haefliger, \emph{Metric Spaces of Non-Positive Curvature},
Grundlehren Math. Wiss. \textbf{319}, Springer, 1999.

\bibitem[Bro]{Brown}
K.~S.~Brown, \emph{Cohomology of Groups}, Graduate Texts in Mathematics \textbf{87}, Springer, 1982.

\bibitem[CG]{CG}
D.~Calegari and D.~Gabai, \emph{Shrinkwrapping and the taming of hyperbolic
$3$-manifolds}, J. Amer. Math. Soc. \textbf{19} (2006), 385--446.

\bibitem[Can]{Can}
R.~D.~Canary, \emph{A covering theorem for hyperbolic $3$-manifolds and its
applications}, Topology \textbf{35} (1996), 751--778.

\bibitem[CM]{CM}
C.~Cao and R.~Meyerhoff, \emph{The orientable cusped hyperbolic $3$-manifolds of
minimum volume}, Invent. Math. \textbf{146} (2001), 451--478.

\bibitem[CFJR]{CFJR}
T.~Chinburg, E.~Friedman, K.~N.~Jones and A.~W.~Reid, \emph{The arithmetic hyperbolic $3$-manifold of smallest volume}, Ann. Scuola Norm. Sup. Pisa Cl. Sci. (4) \textbf{30} (2001), 1--40. \href{https://www.numdam.org/item/ASNSP_2001_4_30_1_1_0/}{Numdam}.

\bibitem[CHK]{CHK}
D.~Cooper, C.~D.~Hodgson and S.~P.~Kerckhoff, \emph{Three-Dimensional Orbifolds and
Cone-Manifolds}, MSJ Memoirs \textbf{5}, Mathematical Society of Japan, 2000.

\bibitem[CS]{CS}
M.~Culler and P.~B.~Shalen, \emph{Paradoxical decompositions, $2$-generator Kleinian
groups, and volumes of hyperbolic $3$-manifolds}, J. Amer. Math. Soc. \textbf{5}
(1992), 231--288.

\bibitem[FS]{FS}
D.~Futer and P.~B.~Shalen, \emph{The underlying manifold of a low-volume hyperbolic $3$-orbifold}, preprint (2026), \href{https://arxiv.org/abs/2609.16212}{arXiv:2609.16212}.

\bibitem[GMM]{GMM}
D.~Gabai, R.~Meyerhoff and P.~Milley, \emph{Minimum volume cusped hyperbolic three-manifolds}, J. Amer. Math. Soc. \textbf{22} (2009), 1157--1215. \href{https://arxiv.org/abs/0705.4325}{arXiv:0705.4325}.

\bibitem[GMMR]{GMMR}
F.~W.~Gehring, C.~Maclachlan, G.~J.~Martin and A.~W.~Reid, \emph{Arithmeticity,
discreteness and volume}, Trans. Amer. Math. Soc. \textbf{349} (1997), 3611--3643.

\bibitem[GM1]{Collar}
F.~W.~Gehring and G.~J.~Martin, \emph{Commutators, collars and the geometry of
M\"obius groups}, J. Anal. Math. \textbf{63} (1994), 175--219.

\bibitem[GM2]{GM}
F.~W.~Gehring and G.~J.~Martin, \emph{Minimal co-volume hyperbolic lattices, I. The
spherical points of a Kleinian group}, Ann. of Math. (2) \textbf{170} (2009),
123--161.

\bibitem[J]{Jor}
T.~J{\o}rgensen, \emph{On discrete groups of M\"obius transformations}, Amer. J.
Math. \textbf{98} (1976), 739--749.

\bibitem[KA]{KA}
\emph{The Knot Atlas}, \href{https://katlas.org/wiki/L7a6}{entry $L7a6$},
planar diagram and Gauss code.

\bibitem[Koj]{Koj}
S.~Kojima, \emph{Deformations of hyperbolic $3$-cone-manifolds}, J. Differential
Geom. \textbf{49} (1998), 469--516.

\bibitem[MR]{MR}
C.~Maclachlan and A.~W.~Reid, \emph{The Arithmetic of Hyperbolic $3$-Manifolds},
Graduate Texts in Mathematics \textbf{219}, Springer, 2003.

\bibitem[MKS]{MKS}
W.~Magnus, A.~Karrass and D.~Solitar, \emph{Combinatorial Group Theory:
Presentations of Groups in Terms of Generators and Relations}, 2nd ed., Dover, 1976.

\bibitem[Mar]{Mar}
G.~A.~Margulis, \emph{Discrete Subgroups of Semisimple Lie Groups}, Ergebnisse der
Mathematik und ihrer Grenzgebiete (3) \textbf{17}, Springer, 1991.

\bibitem[MM]{MM}
T.~H.~Marshall and G.~J.~Martin, \emph{Minimal co-volume hyperbolic lattices, II.
Simple torsion in a Kleinian group}, Ann. of Math. (2) \textbf{176} (2012),
261--301.

\bibitem[MV]{MV}
A.~Mednykh and A.~Vesnin, \emph{Visualization of the isometry group
action on the Fomenko--Matveev--Weeks manifold}, J. Lie Theory
\textbf{8} (1998), 51--66.
\href{https://doi.org/10.5802/jolt.128}{doi:10.5802/jolt.128}.

\bibitem[MS]{MS}
D.~Meintrup and T.~Schick, \emph{A model for the universal space for proper actions
of a hyperbolic group}, New York J. Math. \textbf{8} (2002), 1--7.

\bibitem[Sym]{Sympy}
A.~Meurer et al., \emph{SymPy: symbolic computing in Python}, PeerJ Comput. Sci. \textbf{3} (2017), e103. \href{https://doi.org/10.7717/peerj-cs.103}{doi:10.7717/peerj-cs.103}.

\bibitem[Mi]{Milley}
P.~Milley, \emph{Minimum volume hyperbolic $3$-manifolds}, J. Topol. \textbf{2} (2009), 181--192.

\bibitem[Mos]{Mostow}
G.~D.~Mostow, \emph{Strong Rigidity of Locally Symmetric Spaces}, Annals of
Mathematics Studies \textbf{78}, Princeton University Press, 1973.

\bibitem[NZ]{NZ}
W.~D.~Neumann and D.~Zagier, \emph{Volumes of hyperbolic three-manifolds}, Topology
\textbf{24} (1985), 307--332.

\bibitem[Pra]{Prasad}
G.~Prasad, \emph{Strong rigidity of $\mathbb Q$-rank $1$ lattices}, Invent. Math.
\textbf{21} (1973), 255--286.

\bibitem[P]{P}
A.~Przeworski, \emph{A universal upper bound on density of tube packings in
hyperbolic space}, J. Differential Geom. \textbf{72} (2006), 113--127.

\bibitem[R]{Reid}
A.~W.~Reid, \emph{Traces, lengths, axes and commensurability}, Ann. Fac. Sci. Toulouse Math. (6) \textbf{23} (2014), 1103--1118. \href{https://doi.org/10.5802/afst.1438}{doi:10.5802/afst.1438}.

\bibitem[RZ]{RZ}
M.~Reni and B.~Zimmermann, \emph{Hyperbolic $3$-manifolds as cyclic
branched coverings}, Comment. Math. Helv. \textbf{76} (2001), 300--313.

\bibitem[Rob]{Rob}
D.~J.~S.~Robinson, \emph{A Course in the Theory of Groups}, 2nd ed., Graduate Texts
in Mathematics \textbf{80}, Springer, 1996.

\bibitem[Rol]{Rol}
D.~Rolfsen, \emph{Knots and Links}, Mathematics Lecture Series
\textbf{7}, Publish or Perish, 1976.

\bibitem[Sel]{Sel}
A.~Selberg, \emph{On discontinuous groups in higher-dimensional symmetric spaces},
in \emph{Contributions to Function Theory} (Bombay, 1960), Tata Institute of
Fundamental Research, Bombay, 1960, 147--164.

\bibitem[Ser]{Serre}
J.-P.~Serre, \emph{Trees}, translated by J.~Stillwell, Springer, 1980.

\bibitem[Sta]{Stallings}
J.~Stallings, \emph{Homology and central series of groups}, J. Algebra \textbf{2} (1965), 170--181.

\bibitem[Thu]{Thu}
W.~P.~Thurston, \emph{The Geometry and Topology of Three-Manifolds}, Princeton University lecture notes, 1980, with Chapter~7 by J.~Milnor, \href{https://library.slmath.org/nonmsri/gt3m/PDF/Thurston-gt3m.pdf}{electronic edition 1.1 (2002)}.
\end{thebibliography}
\end{document}